%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=154mm,height=239mm,headheight=14pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,enumitem,needspace,fancyhdr,ragged2e}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Fonollosa's minimum-modulus conjecture for unique multiset sums},
  pdfauthor={Robert Renneson},
  pdfsubject={Additive combinatorics. Proofs, formalization and text generated by AI.},
  pdfkeywords={unique multiset sums, cyclic groups, subset sums, affine doubling, Lean 4}}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=*}
\setlist[enumerate]{label=\textup{(\roman*)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\s}{\sigma}
\newcommand{\C}[2]{\tbinom{#1}{#2}}
\newcommand{\one}{\mathrm{1}}
\newcommand{\F}{\mathcal F}
\newcommand{\pay}{\operatorname{pay}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\claim}[1]{\par\Needspace{3\baselineskip}\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\done}{\unskip\nobreak\hfill\(\square\)\par}
\newcommand{\companionlink}{\space Zenodo archives both implementations
  in \href{https://doi.org/10.5281/zenodo.25136977}{version~1.0.0} of the
  verification software~\cite{renneson}
  (\href{https://github.com/sidequestbob/fonollosa-minimum-modulus/tree/e6ccf3cfecc7f4f59521d5d495be477a24771944}{commit \texttt{e6ccf3c}}).}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Fonollosa's minimum-modulus conjecture\\[3pt]
                   for unique multiset sums\par}
  \vspace{12pt}
  {\large\renewcommand{\thefootnote}{\fnsymbol{footnote}}%
   Robert Renneson\footnote{I initiated and directed this project.
   GPT-6.3 Astra (OpenAI), through ChatGPT and Codex, developed the
   mathematical arguments, wrote the manuscript, formalized the main
   results in Lean~4, and implemented the computational checks. I have
   not personally verified the mathematical arguments or their
   formalization. Section~\ref{sec:verify} describes the scope of the
   machine verification.}\par}
  \setcounter{footnote}{0}
  \vspace{4pt}
  {\small 12 December 2026\par}
\end{center}
\begin{abstract}
An $n$-element subset of a cyclic group is valid if its sum has a unique
representation as a multiset of $n$ elements drawn from the subset.
We prove Fonollosa's conjecture that the least possible group order is
$2^n-2^{\lfloor\log_2 n\rfloor}$ for every $n\ge2$.
Below $2^n$ the possible orders are precisely $2^n-2^j$ with
$j\ge0$ and $2^j\le n$. At the minimum every valid set is an affine
image of the first $n$ powers of two. For $n\ge6$ only one further
family occurs below $2^n$, at order $2^n-2$ for even $n$.
The proof combines rigidity of affine doubling with two counts of
representations containing a repeated label. It also gives exact
orbit counts and a criterion for prescribing two labels.
The minimum and classification are formalized in Lean~4.
OpenAI's GPT-6.3 Astra generated the proofs, formalization and text.
The proof files are available at
\url{https://github.com/sidequestbob/fonollosa-minimum-modulus}.
\end{abstract}

\section{The problem and the results}\label{sec:intro}
\markboth{1.\enspace Main results}{}
Let $G=\Z/M\Z$ with $M>0$, and let $A$ be a set of $n\ge2$ elements
of $G$. Write $\s(A)=\sum_{a\in A}a$. We call $A$ \emph{valid} if,
for every choice of nonnegative integers $(w_a)_{a\in A}$,
\begin{equation}\label{eq:valid}
 \sum_{a\in A} w_a=n,\qquad
 \sum_{a\in A} w_a a=\s(A)\ \text{in }G
 \quad\Longrightarrow\quad w_a=1\ \text{for all }a\in A.
\end{equation}
Write $m(n)$ for the least $M$ admitting a valid $n$-set.
Uniqueness is required only at $\s(A)$. Different multisets
may represent the same residue elsewhere.

\begin{theorem}[Minimum and equality]\label{thm:minimum}
For every integer $n\ge2$,
\[
                m(n)=2^n-2^{\lfloor\log_2 n\rfloor}.
\]
At this modulus the valid sets are precisely the sets
$\{v+u2^i:0\le i<n\}$, where $v\in G$ and $u$ is a unit modulo $M$.
For $n\ge3$ each such set determines $u$ and $v$ uniquely.
\end{theorem}

The first values illustrate how the deficit $2^n-m(n)$ doubles
each time $n$ reaches a power of two.
\[
\begin{array}{@{}c@{\quad}rrrrrrrrrrr@{}}
\toprule
n&2&3&4&5&6&7&8&9&10&11&12\\
\midrule
m(n)&2&6&12&28&60&124&248&504&1016&2040&4088\\
\bottomrule
\end{array}
\]
For example, there are $1\,044\,480$ valid eleven-element subsets
of $\Z/2040\Z$. They form a single orbit under affine permutations.
Section~\ref{sec:counts} also counts those containing a specified pair.

\vfill
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 11B13. Secondary 05D05, 68V20.\\
\textit{Keywords.} Multiset sums, cyclic groups, subset sums, affine doubling, formal verification.}
\clearpage
\input{introduction}
\input{reduction}
\input{path}
\input{rows}
\input{centers}
\input{domains}
\input{exchange}
\input{cuts}
\input{layers}
\input{cycles}
\input{counts}
\input{verification}

\input{references}
\end{document}

%% file: introduction.tex
\subsection{The classification below the subset count}
Put $N=2^n$. Two sets in $G$ are \emph{affinely equivalent} if one
is obtained from the other by $x\mapsto ux+v$ with $u$ a unit.
Such maps preserve \eqref{eq:valid}, since both sides of the sum
identity acquire the same translation $nv$. Use the representatives
\[
 B_n=\{2^i:0\le i<n\},\qquad
 E_n=\{2^i:1\le i<n\}\cup\{2^{n-1}-1\},
\]
with all entries read modulo the order in question.

\begin{theorem}[Admissible orders and affine classes]\label{thm:class}
Suppose $n\ge2$ and $0<M<N$. A valid $n$-set exists if and only if
\begin{equation}\label{eq:spectrum}
            M=N-2^j,\qquad j\in\Z_{\ge0},\qquad 2^j\le n .
\end{equation}
At each such order $B_n$ is valid. For even $n\ge4$ at $M=N-2$
there is also the class of $E_n$. These are all the classes except
for one additional class at $(n,M)=(4,15)$ and four at $(5,30)$,
listed in Section~\ref{sec:reduce}.
\end{theorem}

The largest allowed deficit $N-M$ gives the minimum in
Theorem~\ref{thm:minimum}. The classification also determines the
internal structure of a valid set. For $2<M<N$ there is exactly
one nontrivial cycle under a map $x\mapsto 2x-c$, even when the
center $c$ may vary (Section~\ref{sec:cycles}). Its rigidity gives the
uniqueness of the affine parameters at the minimum. Section~\ref{sec:counts}
counts the sets at every admissible order and determines which
differences can occur between two of their elements.

\begin{example}\label{ex:six}
For $n=6$ the orders below $64$ are $60,62,63$. At $62$ the two
classes have the same five-cycle under doubling. The sixth label
distinguishes them. In $B_6$ the label $1$ has the same double as
$32$. In $E_6$ the label $31$ maps to $0$, outside the set.
Injectivity of doubling on a set is invariant under affine equivalence.
\end{example}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,vertex/.style={circle,draw,thin,
minimum size=6.5mm,inner sep=0pt,font=\small},every edge/.style={draw,->,shorten >=1pt}]
 \foreach \x/\lab/\extra in {0/B_6/1,7.3/E_6/31}{
   \begin{scope}[xshift=\x cm]
   \node at (-3.05,1.12) {$\lab$};
   \foreach \k/\a in {0/2,1/4,2/8,3/16,4/32}
       \node[vertex] (p\k) at ({1.48*cos(162-72*\k)},{.98*sin(162-72*\k)}) {\a};
   \foreach \i/\j in {0/1,1/2,2/3,3/4,4/0} \path (p\i) edge (p\j);
   \node[vertex] (s) at (-3.05,.30) {\extra};
   \ifnum\extra=1
      \path (s) edge (p0);
   \else
      \node[vertex,dashed] (z) at (-3.05,-.97) {$0$};
      \path (s) edge (z);
   \fi
   \end{scope}
 }
\end{tikzpicture}

{\small Doubling modulo $62$. The dashed vertex lies outside $E_6$.}
\end{center}

\subsection{Motivation and prior work}
Fonollosa~\cite{fon} posed the problem in connection with the permanent.
For an $n\times n$ matrix $X$ of indeterminates, assign a residue
$a_j$ to column $j$ and form
\[
                 \prod_{i=1}^{n}\left(\sum_{j=1}^{n}X_{ij}z^{a_j}\right)
                    \pmod{z^M-1}.
\]
The coefficient at $\s(A)$ contains every permutation monomial.
It equals the permanent precisely when no other column multiplicities
reach that residue. Thus $m(n)$ is the least cyclic order for this
coefficient extraction with arbitrary column labels.

Fonollosa determined the least modulus for the particular labels
$2^i-1$, a translate of $B_n$, and conjectured the same minimum
over all sets~\cite[Conjecture~1]{fon}. For general finite abelian
groups, Inal~\cite{inal} obtained the minimum $2^{n-1}$, attained by
elementary abelian $2$-groups. The lower bound has a short explanation.
Translate one label to zero. Distinct subsets of the other $n-1$
labels have distinct sums, since one can pad a shorter subset with
zeros and then adjoin the complement of the longer subset. Cyclicity
places stronger restrictions. Sitjar~\cite{sit} proved a general
improvement and reported the exact values $248$ and $504$ at sizes
eight and nine. Heugh~\cite{heugh} obtained $1016$ at size ten.
Hsieh~\cite{hsieh} proved the cyclic bound
$(23/16)2^{n-1}$ for $n\ge3$ and formalized the value $124$ at
size seven. None of the large searches at these sizes is needed here.

Three ideas from earlier work enter the proof. Projecting an
antipodal pair reduces the number of labels by one~\cite{hsieh}.
Soto's arguments for long doubling paths and cycles~\cite{soto}
compare gaps between sums of the remaining labels. We show that
four consecutive labels already suffice when doubling is injective.
Hamilton's repeated-sum layers~\cite{ham} motivate keeping track
of the length of a representation. The same counts of exchanges
between two repeated labels constrain all these lengths.

\subsection{How the proof fits together}
Section~\ref{sec:reduce} removes antipodal pairs and determines all
possible lifts. The resulting problem is to classify a set $A$
on which doubling is injective. For each $c$ draw an arrow from
$b$ to $2b-c$ whenever both belong to $A$. Four consecutive
distinct labels force one of the two claimed forms by
Lemma~\ref{lem:path}. In their absence, Lemma~\ref{lem:center}
limits each center to six arrows.

The key quantity measures how often a doubled label can be replaced
by another one. Fix distinct labels $b,a$. Choose a subset $U$ of
$A\setminus\{b,a\}$ uniformly and ask whether there exists a subset
$V$ of the same exterior with
\[
             |U|=|V|,\qquad 2b+\s(U)=2a+\s(V).
\]
Let $R$ be the probability of success averaged over the pair.
Canceling $U\cap V$ leaves two disjoint sets of size $r$.
Each such exchange accounts for a fraction $4^{-r}$ of the choices
of $U$. Section~\ref{sec:rows} bounds the sum of these fractions
at a fixed displacement by refining the permutation argument for
the set-pairs inequality. Section~\ref{sec:ex} accounts for the
dependence between displacements and gives $R\le67/256$.

To see why $R$ must also be large, compare $2b+U$ with
$2a+\bar U$, where $\bar U$ is the complement in the exterior.
If the former has a representation using $a$ and the latter one
using $b$, deleting those letters leaves a representation of $A$.
Validity forces the two remainders to be complementary subsets
and hence forces an exchange. Otherwise at least one sum has a
label missing from \emph{every} representation of the given length.
There is limited room for these missing incidences in a group
of order less than $N$.

For $n\ge100$, Section~\ref{sec:cuts} counts these incidences on
bipartite graphs and proves
\[
  9.68 R\ \ge\
  4.61-5.7\,\frac{n-2}{n^2}-\frac{2n}{n-1}(2M/N-1)
  \ >\ 9.68\,\frac{67}{256}.
\]
For $6\le n\le99$, Section~\ref{sec:layers} separates double
and triple occurrences at each length. The resulting moment
identities and the two-center restrictions of Section~\ref{sec:domains}
give a contradiction by an exact linear combination for each $n$.
Section~\ref{sec:verify} identifies the computations, their
certificates and the corresponding Lean statements.

\medskip
\noindent\textit{Notation.} The parameters $n,M,N=2^n$ are fixed within
each stage. In Sections~\ref{sec:ex}--\ref{sec:layers}, $R$ always
denotes the exchange probability and $d=\binom n2$ counts label
pairs. In the applications we use $L=n-j$ for the cycle length
parameter in \eqref{eq:spectrum}. Other indices are local.

%% file: reduction.tex
\section{Reduction to injective doubling}\label{sec:reduce}
\markboth{\thesection.\enspace Antipodal reduction}{}
A \emph{word} is a multiset of labels from $A$. A word is \emph{repeated}
if some label occurs more than once, and \emph{squarefree} otherwise.
We identify squarefree words with subsets. A \emph{rival} of a subset
is a different word of the same length and sum. Its existence
contradicts validity, since adjoining the complement of the subset
would give a second representation of $A$.

The length $|X|$ of a word counts multiplicity. We use
$+$ between words for addition with multiplicity, and sometimes
denote a word's sum by the word itself in an equation in $G$.
When recording choices among all $2^n$ subsets we also call a
subset a \emph{mask}. We write $\s(X)$ for the sum with multiplicities.

When doubling is injective on $A$, all unordered two-letter sums
including doubles determine their pair. Hence each nonzero difference
determines its ordered pair. This will often let us recover two
specified labels from an equation. In a cyclic group, $2x=y$ has
at most two solutions, even when doubling on the ambient group is
not injective.

\begin{theorem}[Injective case]\label{thm:base}
Suppose $n\ge6$, $A$ is valid, $M<N$, and
doubling is injective on $A$. Then up to translation and a unit
the only possibilities are $B_n$ at $M=N-1$ and, for even $n$,
$E_n$ at $M=N-2$. We call these the basic forms.
\end{theorem}

We first deduce Theorem~\ref{thm:class} from Theorem~\ref{thm:base}.
Sections~\ref{sec:path}--\ref{sec:layers} prove the base theorem, without
using any classification of smaller sets.

\subsection{Projection and lifting}
Call two distinct labels with equal doubles \emph{antipodes}. If doubling on $A$ is not injective then $M=2m$ and $A$ contains
$a,a+m$. Two such pairs would contradict subset uniqueness by
switching one member of each. Thus projection modulo $m$ gives a
set of size $n-1$. To prove validity, let $\pi$ denote projection and suppose a
word $W$ represents $\pi(A)$ at length $n-1$. Lift its letters
arbitrarily to $A$. The missing summand has residue $\pi(a)$
modulo $m$, so exactly one of $a,a+m$ completes the sum to $\s(A)$.
Validity forces the completed word to be $A$. Projecting with
multiplicity and canceling one copy of $\pi(a)$ gives $W=\pi(A)$. Projection preserves the ratio
$M/2^n$. Repeat until doubling is injective.

Conversely, an antipodal lift splits one label, taking both preimages,
and takes exactly one preimage of every other label. Normalizing the
projected set by a translation or unit is harmless, since every unit
modulo $m$ has an odd lift coprime to $2m$.

\claim{Closure under lifting} Suppose $a,a+m$ are the split pair
in a valid lift, $y$ is occupied and $c=2a-y$ reduces to zero
modulo $m$. Here an occupied
residue is a member of the set at the indicated modulus. If $x\in A$
and $\pi(2x-c)\in\pi(A)$, then $2x-c\in A$. Otherwise
$a,a+m,2x-c+m$ are three distinct occupied labels and have the
same sum as $x,x,y$. They are distinct since the missing preimage
is away from the split pair. Translating by $-c$ makes the
corresponding map ordinary doubling.

\claim{Binary lifts} Let the projected set consist of the first $r$
powers of two, starting at $1$, at $m=2^r-2^j$ with $r\ge2$,
$2^j\le r$. Assume they are distinct. It is closed under doubling.
Choose $y$ over twice the split label and apply closure. In the
translated lift the $r$ powers $2,\ldots,2^r$ are all present
and distinct, since doubling embeds $\Z/m\Z$ in $\Z/(2m)\Z$.

Write $u$ for the remaining label. For $j=0$ the even powers
project onto a cycle, so $u$ is the other lift of one of them.
It is odd and coprime to $m$. Multiplication by $u$ permutes the
even powers since it does so on the cycle and the even preimages
are unique. For $j\ge1$ the even powers project onto precisely the
original powers other than $1$. Thus $u$ is $1$ or $1+m$, is a
unit, and fixes the even powers by multiplication. In both cases
the set is a unit multiple of the first $r+1$ powers.

Put $n=r+1$ and $i=j+1$. If $2^i>n$, the full sum $2^n-1$ reduces
to $2^i-1\ge n$ modulo $2m$. As $i<n$, the latter amount uses
$i$ binary coins, splittable into exactly $n$ coins. This is a
different word by its integer sum. Therefore $2^i\le n$.

\claim{The even exception is terminal} Let $r\ge4$ be even and
$h=2^{r-1}-1$. The base modulo $2h$ consists of $h$ and the
cycle of $r-1$ even powers. Work modulo $4h$. If $h$ splits,
delete $h,3h$, whose sum is zero. At each projected cycle edge,
replacing the lifted successor by two copies of its lifted
predecessor changes the sum by $0$ or $2h$. Two of the at least
three edges have the same change. Apply both replacements to the
original successor occurrences, restoring the length and sum
with a repeat. Even for consecutive edges, the last output split
can be chosen so that both copies of its predecessor remain.

If a cycle label splits, use closure on the even part alone,
translating by $0$ or $2h$. The odd label $t$ is still $h$ or $3h$.
The doubles of the lifted cycle labels form a cycle upstairs,
since doubling depends only on the projection and permutes the
cycle downstairs. This cycle has sum zero by doubling, and the
extra even label is $y+2h$ for a cycle member $y$. As $2t=2h$,
the full sum is $3t+y$. Use three copies of $t$ and split $y$
along the cycle to length $r-2$, obtaining a repeated rival
of length $r+1$.

\subsection{Small bases and attainment}
For $1\le r\le5$, all valid sets with injective doubling at
$m<2^r$ have the following representatives. The size-one row
is included because projection can reach a singleton.
\[
\begin{array}{crl}\toprule
r&m&\text{Affine representatives}\\\midrule
1&1 &(0)\\
2&3 &(0,1)\\
3&7 &(0,1,3)\\
4&14&(0,1,4,6)\\
4&15&(0,1,3,7),\quad (0,1,3,10)\\
5&31&(0,1,3,7,15)\\\bottomrule
\end{array}
\]
The computation in \texttt{local.py}, function \texttt{bases},
translates one label to zero and chooses the remaining $r-1$ from
$1,\ldots,m-1$ for each $r\le m<2^r$. Check distinct doubles
and test all nondecreasing length-$r$ words for the prescribed
sum. For valid sets take the least sorted tuple over units and
translations putting a label at zero. This suffices since a least
tuple must begin at zero.

The row at $14$ is the even exception. The singleton has only
the lift $\{0,1\}$ at $2$, with no further valid lift. For the
extra class $(0,1,3,10)$ at $15$ the valid lifts at $30$ are
\[
  (0,1,3,15,25),\quad(0,1,4,6,16),\quad
  (0,1,4,16,24),\quad(0,1,9,15,19)
\]
up to equivalence. None has a further valid lift. This uses the
same word test, trying each split label and every choice of one
preimage at each other label. Thus no extra class affects the
classification for $n\ge6$ or the lower bound for $2\le n\le5$.
In the binary case $2^j\le n$ gives
$2^j\le2^{\lfloor\log_2 n\rfloor}$, and the even exception has
deficit only two. This proves the claimed lower bound subject
to the base theorem.

\subsection{The constructions}
For $n=2$ every pair of distinct labels is valid, giving the orders
$2,3$ below $4$. For
$n\ge3$ all the indicated binary sets have distinct labels since
$M>2^{n-1}$. Carry any two equal powers to the next power,
carrying a pair of top powers to $2^j$. Length strictly decreases.
A repeated word of length $n$ with the required sum would reduce
to a proper subset whose integer sum in $[0,2^n-2]$ is congruent
to $2^n-1$. This forces the sum $2^j-1$ since $2M>2^n-1$.
The original integer sum was at least $n$, so a top carry occurred.
After the last top carry a coin at least $2^j$ survives or is
carried to an even larger coin, a contradiction.

The even exception is valid too. A word with its length and sum
must use an odd number of involutions, leaving a nonempty word
of length at most $n-1$ on the even cycle with sum zero. Dividing
by two modulo $2^{n-1}-1$ gives a zero-sum word on a binary cycle.
Cyclic carrying must end in a nonempty zero-sum subset, necessarily
the full cycle by its integer sum. Thus the original word already
used all $n-1$ cycle labels and just one involution.
This proves Theorem~\ref{thm:class} subject to Theorem~\ref{thm:base}.
In particular the least order is attained by $B_n$ alone up to
affine equivalence. Indeed for $n\ge4$ its deficit is at least four,
and the two smaller sizes follow from the preceding list.\done

%% file: path.tex
\section{Four successive labels force the classification}\label{sec:path}
\markboth{\thesection.\enspace Four successive labels}{}
Through Section~\ref{sec:layers} suppose $n\ge6$, $A$ is valid,
$M<N$, and doubling on $A$ is injective. For $c\in G$ draw the
arrows $b\to 2b-c$ whose two ends are labels of $A$.
The \emph{domain} $D_c$ consists of their inputs. Outputs are
distinct and every component with an arrow is a directed path
or cycle. We call $c$ a center and $|D_c|$ its size. A center
in $A$ has only its loop, since a further arrow would equate
an ordinary pair with a double. Translation by $-c$ sets the
center to zero. A \emph{split} at center zero replaces an
occurrence of an output by two copies of its input, preserving
the sum and increasing the length by one.

\begin{lemma}[Continuation of a doubling path]\label{lem:path}
If $g,2g,4g,8g$ are distinct labels, then
$16g\in A\cup\{0\}$. In consequence, four consecutive distinct
labels at any center imply a basic form.
\end{lemma}

The proof has two parts. First we bound the total lengths of the
gaps between subset sums outside the path. If $16g$ is missing
and nonzero, we show that the average gap is at least $16$,
contradicting $M<2^n$. We then iterate continuation and analyze
the possible endpoints of the resulting orbit.

\subsection{Gaps between exterior sums}
Work at center zero. Use the four indicated labels as a core and call all the others
exterior. We use exterior marks as in the path method of
\cite{soto}. The extra comparison below involves two moves
ending over the same subset.

Write $o$ for the order of $g$ and let $E$ be the remaining $n-4$
labels. Write $\s(V)$ for the sum of an exterior word, and
$b(V)=\s(V)-|V|g$ for its mark. An integer $v$ is payable by $t$
coins of values $1,2,4,8$ precisely when
\[
 \pay(v,t):\quad v\ge t\ge0,\qquad
                   \lfloor v/8\rfloor+\wt(v\bmod8)\le t.
\]
Here $\wt$ counts binary ones. Carrying to eights gives the
minimum length, and splitting realizes each length up to $v$.
In particular $\pay(15,4)$ has just the original payment.

If $U$ is squarefree, $V$ is any exterior word and
$b(U)-b(V)=jg$, $e=|U|-|V|$, then $\pay(15+j+e,4+e)$ would
give a rival to the core together with $U$, using $V$ and those
coins. This is impossible unless $j=0$ and $U=V$ as words.
Consequently exterior subsets have distinct marks, by orienting
equal marks with $e\ge0$ and appending $e$ ones.

In each occupied coset of $\langle g\rangle$, order the marks by
positive steps of $g$. Let $f(S)$ be the successor of $S$. Its
type at $S$ is $r=(m,d)$, the gap in steps and the gain
$|f(S)|-|S|$. A singleton has gap $o$. Over all $D=2^{n-4}$ marks,
$\sum m\le M$ and $\sum d=0$. Define
\[
 T((u,h),(m,d))=\pay(15+u+h-m-d,\ 4+h-d).
\]
Writing $\mathbf0=(0,0)$, we necessarily have
\[
 m\ge12,\quad 7d<m,\quad T(r,\mathbf0),\ T(\mathbf0,r)
                     \text{ both false}. \tag{P1}\label{eq:P1}
\]
The last conditions follow by comparing the endpoints in both
directions. If $m\le11$ and $d\le0$, pay $15-m$ in four coins,
then append $-d$ ones in reverse. For $1\le m\le11$ and $d\ge1$,
pay $16+m$ in five coins and append $d-1$ ones. If $7d\ge m$,
the amount $15+m+d$ is at most $8(d+2)-1$, payable with $4+d$
coins by the minimum length formula. These contradictions give \eqref{eq:P1}.

Suppose now that $16g\notin A\cup\{0\}$. Then $24g\ne0$. Indeed,
if $o\mid24$ we have $o\ge12$ by \eqref{eq:P1}, and $o=12$ gives $16g=4g$.
For $o=24$ there are at most two marks per coset. Two require
both gaps $12$ and both gains zero by \eqref{eq:P1}, since positive gain
at gap $12$ is excluded. The fraction of marks
in such pairs is at most $1/2$. To see this, reduce each move to
disjoint removed and added sets $P,Q$ of equal size $p\ge1$ and
displacement $12g$. Two distinct reduced moves satisfy $P\cap Q'\ne
\varnothing$ and $P'\cap Q\ne\varnothing$, since otherwise a
squarefree side in $P+Q'=P'+Q$ (in value) has a rival. In a random
permutation the events that $P$ precedes $Q$ are therefore disjoint.
Each move applies to a fraction $4^{-p}\le\frac12\binom{2p}p^{-1}$
of the cube. Thus at least $3D/4$ cosets are occupied, giving
$M\ge18D$, impossible.

\subsection{Comparing moves}
Let $P_S=S\setminus f(S)$ and $p_S=|P_S|$. A sender $S$ sends
its weight equally to $R=S-\{i\}$ for $i\in P_S$. Write $a=(u,h)$
for its type and $r=(m,d)$ for the receiver type. Then
\[
 T(a,r)\ \text{is false},\qquad
               T(r,a)\ \Longrightarrow\ i\in f(R). \tag{P2}\label{eq:P2}
\]
Compare $f(S)$ and $f(R)+i$. The former omits $i$, and the latter
is squarefree if $i\notin f(R)$. A plus sign adds multiplicities.

Suppose $S_i=R+i$ and $S_j=R+j$ both send to $R$, with types
$a,b$ respectively. Then
\[
              T(a,b)\ \Longrightarrow\ j\in f(S_i). \tag{P3}\label{eq:P3}
\]
Indeed otherwise $f(S_i)+j$ is squarefree and omits $i$. Compare
it with $f(S_j)+i$ as in \eqref{eq:P2}. Call the senders siblings.

Here is the additional constraint. Use coordinatewise addition
of types. If
\[
   T(a,b),\ T(b,a),\ T(r,a+b)\ \text{hold},\qquad r\ne a+b,
\]
then
\[
                P_{S_i}\cap P_{S_j}\cap f(R)\ne\varnothing. \tag{P4}\label{eq:P4}
\]
To prove this, put $v_S=\mathbf1_{f(S)}-\mathbf1_S$ and
$v=v_{S_i}+v_{S_j}-v_R$. If \eqref{eq:P4} fails then $v\ge-1$ coordinatewise.
On $R$ any double deletion is offset by $-v_R$. Off $R$, \eqref{eq:P3}
cancels the deletion at $i$ and at $j$, and other positions can
only lose one. Thus $\mathbf1_E+v$ is a word. Together with the
payment $T(r,a+b)$ it has the full sum and length. The payment
can be the original one only for $r=a+b$, excluded here.
This proves \eqref{eq:P4}, which in particular forces both $p_{S_i},p_{S_j}
\ge2$.

\subsection{Weights and global caps}
Use the following primary weights $w$. Types not listed have weight zero.
\[
\begin{array}{c|rrrrrr}
 a&(12,-1)&(12,0)&(13,-1)&(14,0)&(15,0)&(15,1)\\ \hline
 w(a)&2&5&1&2&1&4
\end{array}
\]
Every primary sender has $p_S>0$. This is automatic for negative
gain. At zero gain inclusion would give $ug=0$ with
$u\in\{12,14,15\}$, so $16g$ would equal $4g,2g$ or $g$. At gain one it would add the label $16g$. As a secondary
rule, a subset of type $(26,2)$ or $(29,3)$ with $p_S>0$ sends
one unit, again equally over the $p_S$ deletions.

Call $(13,-1)$ type $B_0$, $(12,0)$ type $R_0$, and $(15,1)$ type
$H_0$. Among $k$ primary siblings, \eqref{eq:P3} holds in every direction
out of a non-$B_0$ type and between any two $B_0$ types, by the
payment test. The $B_0$ senders together cost at most one. A
non-$B_0$ sender of gain $h$ has $p_S\ge\max(1,k-1-h)$, by the
required additions. For $k\ge4$ this gives at most
\[
      \max\{kV_k,\ 1+(k-1)V_k\},\qquad
                V_k=\max\{5/(k-1),4/(k-2)\}.
\]

This is at most eight for $k\ge4$ and $20/3$ for $k\ge5$.
For $k=1,2$ the bound ten suffices. For $k=3$ each non-$H_0$
sender costs at most $5/2$, and each $H_0$ at most four.
Three $H_0$ senders cannot all have $p_S=1$, since each image
would be $R$ with the other two sibling indices added. Comparing
the three sum increments gives three equal doubles in a cyclic group.
Hence the primary receipts are always at most eleven.

Among $k$ secondary siblings \eqref{eq:P3} applies in both directions.
For $k>0$ the total is at most $k/\max(1,k-4)\le5$.

\subsection{Small arithmetic certificate}
Write $c=m-16-2d$. The term $-2d$ has zero total
over all marks. It changes the local inequalities while preserving
the average gap. We claim that every receiver has
\[
          \text{incoming}\le c+w(r)+\text{secondary outgoing}. \tag{P5}\label{eq:P5}
\]
For $c\ge16$ the caps give this. Otherwise, \eqref{eq:P1} confines $r$ to
$12\le m\le44$, $-10\le d\le6$. Of the 137 types satisfying \eqref{eq:P1}
and $c<16$, none admits secondary receipts by \eqref{eq:P2}. For $c\ge11$
this suffices. In the rest $c+w(r)\ge0$. The table lists every
remaining type allowing primary receipts, with an upper bound $U$
on incoming minus secondary outgoing.
\[
\begin{array}{c|rrrrrrrr}
 r&(12,0)&(15,1)&(19,1)&(22,2)&(24,-1)&(24,0)&(25,0)&(25,1)\\ \hline
 c+w(r)&1&1&1&2&10&8&9&7\\
 U&1&1&1&1&20/3&15/2&20/3&20/3\\[3pt]
 r&(26,0)&(26,1)&(26,2)&(27,1)&(28,1)&(28,2)&(29,2)&(29,3)\\ \hline
 c+w(r)&10&8&6&9&10&8&9&7\\
 U&7&20/3&6&9&8&8&8&7
\end{array}
\]
One further type $(30,2)$ has $c=U=10$. Here is an exact recipe
to reproduce the table. List the permitted types $a$ by \eqref{eq:P2}.
For five or more senders use $20/3$, or one if only $B_0$ occurs.
For one to four senders list multisets of permitted types (1573
lists overall). Start the bound for $p_{S_i}$ at the larger of one
and the number of other indices required by \eqref{eq:P3} minus the gain.
Raise it to at least two for every sibling involved in \eqref{eq:P4}.

For two $R_0$ senders at least one denominator is two or more,
since otherwise they swap the indices and $24g=0$. For three $R_0$
senders with \eqref{eq:P4} applying to each pair, at least one denominator
is three or more. Otherwise each removes its own index and one
member of $R$, common to all by \eqref{eq:P4}, and adds the other two indices.
This forces three equal doubles. Use the three-$H_0$ exception
above as well. Sum the weights divided by the lower bounds.
For either secondary receiver all allowed incoming types have
$T(r,a)$ true. If $k>d$, subtract one since \eqref{eq:P2} forces at least
$k$ additions and hence a deletion. Take the maximum including zero.
The function \texttt{arithmetic} in \texttt{local.py} checks these inequalities with fractions.

Summing \eqref{eq:P5}, the transferred weights cancel. Since the gains sum to
zero, $M\ge\sum m\ge16D=N$. This contradiction proves the extension.

\subsection{From extension to the antipode-free classification}
Following the orbit and applying
the extension just proved to the last four distinct labels, we reach zero or
return to the initial label. Returning first to any later label
would give two distinct predecessors. In the zero case the orbit
has $p\ge4$ labels and order $W=2^p$. All $2^{n-p}$ exterior marks
taken with respect to the whole orbit are distinct as before.
Two marks in one coset have a directed gap $m\le W/2$. For
nonpositive gain $d$ one can pay $W-1-m$ with $p$ coins and append
$-d$ ones in reverse. For positive gain pay $W+m$ in $p+1$ coins
and append $d-1$ ones. The first payment uses binary digits and
splits. The second uses two top coins for $W$ and at most $p-1$
binary digits for $m$ before splitting. Thus each coset has at most
one mark, giving $M\ge N$.

In the return case there is a cycle of length $p\ge4$. For
completeness we give the needed shortest word argument. Keep every
mask whose complement meets the cycle. There are $J=N/2^p$ unkept
masks. Every kept mask is unique among words of at most its length,
since one may adjoin its complement and split a cycle element into
two copies of its predecessor as often as needed. A last split always leaves a repeated word. The kept sums
form a set $B$ of size $N-J$ with $g_0=M-|B|<J$ holes.

If $b\in A$ has $\delta=2b\notin A\cup\{0\}$, on kept masks define $F(S)=T$
when $T$ is kept and $\s(T)=\s(S)+\delta$. If $h$ sources are undefined, $h\le g_0$ by injectivity of translation. A defined
source has gain $d\le1$ by comparison to $S+b+b$. It has at least
one deletion. Send a unit equally over its deletions to $R=S-i$,
which is kept. If defined there, the gain must be strictly higher,
or $F(R)+i$ would rival $T$. As in \eqref{eq:P3}, for $k$ siblings of a common
gain $d$, each image contains the other $k-1$ indices. The incoming
weight at gain zero is at most two, and the same holds at gain one.
Indeed only $k=3$ can exceed two at gain one, and that would
require two singleton deletions, giving equal doubles of two
indices, impossible here. For $k\ge4$ the bound is $k/(k-2)$
and for gain zero and $k\ge2$ it is $k/(k-1)$.

Writing $N_i$ for the number of sources of gain $i$, we have $N_1\le2h$, $N_0\le2(h+N_1)\le6h$.
Every member of the generated subgroup is a word sum by finiteness.
Shortest word length on the generated subgroup agrees with the kept
ranks. Its increments under translation by $\delta$ sum to zero and
are at most two, by appending $b+b$. Hence the number of negative
gains is at most $N_1+2(g_0+h)$. Counting masks gives
\[
                  N\le J+13h+2g_0<16J,
\]
impossible for $p\ge4$. Therefore every double lies in $A\cup\{0\}$.

Two cycles cannot coexist, since one could delete the first
zero-sum cycle and split along the second to restore the length.
No outside path enters the cycle, by injectivity. A path ending
at the involution with at least two labels also yields a rival
by deleting the cycle, adding pairs of the involution and, for
an odd deficit, splitting a path output once. Only the involution
alone can remain outside the cycle.

The generator of the cycle has order dividing $2^p-1$. Its order is
at least $2^{p-1}$, since subtracting one label from the others
gives distinct sums for all their subsets. Indeed after translation
the zero label pads the shorter side of any alleged equality,
contradicting subset uniqueness. Thus its order is $2^p-1$.
With or without the involution the generated subgroup has order
$N-2$ or $N-1$, respectively, so this is $M$ since $M<N$. In the
former case odd $n$ gives an immediate rival of $n$ copies of the
involution. Since a generator of a subgroup of order $2^p-1$ is a unit
multiple of $1$ at modulus $2^p-1$ or of $2$ at twice that
modulus, this gives exactly the basic forms.\done

%% file: rows.tex
\section{Signed subsets at a fixed displacement}\label{sec:rows}
\markboth{\thesection.\enspace Signed subsets}{}
In an exchange between two subsets, common labels cancel.
We record the remaining labels with their signs. The next estimates
control both the frequency of exchanges and the number of arrows
at a center. They use validity and injectivity of doubling, with
no hypothesis on the number of arrows.

A \emph{row} $P-Q$ consists of disjoint sets of positive and negative
positions. It has sizes $(p,q)=(|P|,|Q|)$, displacement
$\s(P)-\s(Q)$, and mass $2^{-p-q}$. We may negate all rows
to interchange signs. Rows at a common displacement and a
common $p-q$ cross both ways, meaning that $P\cap Q'$ and
$P'\cap Q$ are nonempty for distinct rows. Indeed the words
$P+Q'$ and $P'+Q$ have equal length and sum and are different,
so neither is a subset. More generally, in a family crossing
both ways, each row specifies a disjoint event on the cube of
subsets by requiring inclusion of $P$ and exclusion of $Q$.
Its probability is the mass. A second disjointness argument,
the permutation proof of the Bollob\'as set-pairs inequality~\cite{boll},
uses a uniform ordering of all the labels. The events that all of
$P$ precedes all of $Q$, called separations, are disjoint, so
\[
             \sum\frac1{\C{p+q}p}\le1,\qquad
             R(p,q)=2^{-p-q}\C{p+q}p . \tag{S1}\label{eq:S1}
\]
Thus the total mass $\F$ is at most the maximum of the displayed
ratios $R(p,q)$. A position used in at most one sign can be
stripped, leaving both crossings intact, even if some rows
omit it. If used in every row, restoring it costs a factor $1/2$
in mass.

\begin{lemma}[Mass of signed subsets]\label{lem:rows}
All the following hold on any subset of the
labels and for any subfamily at the indicated fixed displacement.
\begin{enumerate}
\item For balanced rows $p=q$ at nonzero displacement let $m_i$
count those of rank $i=p$. We have $m_1\le1$, $m_2\le3$,
$\F<1/3$. With $B=67/256,\ \delta=(B-1/4)/2$, if $m_1=0$ then
\[
                   \F\le B+e-em_2\qquad (e=0,\delta). \tag{S2}\label{eq:S2}
\]
\item For gain one, $p=q+1$, $q\ge1$, at most two rows have
sizes $(2,1)$ and $\F\le9/32$.
\end{enumerate}
\end{lemma}

\noindent\textit{Proof of Lemma~\ref{lem:rows}.} First $m_1\le1$ by difference
uniqueness. For \eqref{eq:S2} we prove respectively
$2555/9792$, $B$ and $1/4$ as upper bounds for $\F$ when
$m_2=0,1,\ge2$. The proofs use \eqref{eq:S1} with either a refined
count of orders or conditioning on four to six positions.

\subsection{The graph at rank two}
The estimate $m_2\le3$ also occurs in \cite{heugh}. Here is a
short graph argument.
Form the simple graph with edges $P$, since each $P$ determines
its $Q$ by uniqueness. For each edge, $Q$ meets every other edge
and misses its own endpoints. A vertex of degree three would have
three neighbors $a,b,c$, with the edge to $a$ using $Q=\{b,c\}$
and cyclically. This gives $2a=2b$, impossible. Larger degrees
are excluded by the size of $Q$.

Take four edges if possible, with their own negative sets. Up to
isolated vertices the graph is a union of paths and cycles.
A triangle and a separate edge are impossible, since each
triangle edge needs the opposite vertex and an endpoint of the
separate edge. Two choices of the latter agree, giving equal
doubles. In a four-cycle the negative sets are the opposite edges,
again giving equal doubles by comparing adjacent edges. In a
three-edge path and a separate edge the middle edge needs three
vertices. For two paths of two edges, the two edges in the first
path need the opposite leaf and the center of the other path,
forcing equal doubles. With three or four components a suitable
edge needs at least three vertices, taking an edge of the two-edge
path if one exists.

There remains a path $a,b,c,d,e$ in order. The middle two edges
$bc,cd$ use $ad,be$. The first edge needs $c$ and one of $d,e$.
Choosing $d$ gives $2a=2c$ by comparison to $bc$, so it uses
$ce$. Likewise the last edge uses $ca$. Add the displacements
on the end edges and subtract those on the middle edges.
This gives $4c=a+b+d+e$, a contradiction.

\subsection{One inversion in an ordering}
We give details of a refinement of \eqref{eq:S1} used several times.
Mark some rows of sizes $(p,q)$ at a common displacement.
From a separation of a marked row swap its last positive $s$
and first negative $t$. The resulting orders, called images,
have induced order on $U=P\cup Q$
\[
                   P\setminus\{s\},\quad t,\quad s,\quad
                                      Q\setminus\{t\}.
\]
This is a bijection for each marked row. Its images have probability
$1/\C{p+q}p$, with the $pq$ choices of endpoints equiprobable.

\claim{Intervals} At any fixed order the image intervals
$[\ell_i,r_i]$ from the position of $t_i$ to that of $s_i$
have distinct left endpoints. For equal left endpoints crossing
would require each right endpoint to be later than the other.
Likewise the right endpoints are distinct. Order by increasing
left endpoint. For $i<j$, crossing of $P_i$ with $Q_j$ requires
$r_i=\ell_j$ or $r_i>r_j$. In the second case the two crossings
require $s_i\in Q_j,t_i\in P_j$. In the first case no left
endpoint can be later than $\ell_j$ and none can be strictly
between $\ell_i,\ell_j$. The latter would require a right endpoint
both below $r_i$ and at least $\ell_j$. Thus only the last two
intervals can touch.

In particular the image multiplicity for marked rows of sizes
$(2,2)$ is at most two. If there are three, the last two must
share one positive and one negative, the first pair of endpoints
in reversed roles. Their remaining difference determines the
other two labels, a contradiction. For sizes $(2,3)$ multiplicity
is at most three, since four images would force the last two to
share two positions of each sign and the remaining label is
determined as well.

\claim{Coverage} Fix an image with its order on $U$. A separated
row in it must have $P'\cap Q=\{t\}$ and $Q'\cap P=\{s\}$.
Consequently all candidate positives on $U$ lie in the first
$p$ positions, negatives in the last $q$. The candidates cross
off $U$. For $i,j$ exterior positive and negative labels
respectively, the conditional probability of separation is
\[
 \frac{\C{p+q}p}{\C{p+q+i+j}{p+i}}
 =\frac{1}{\C{i+j}i}
   \frac{\C{p+q}p\C{i+j}i}{\C{p+q+i+j}{p+i}}. \tag{S3}\label{eq:S3}
\]
Indeed, interleave the first $p$ labels with the exterior positives
and the last $q$ with the exterior negatives. The two parts
must be consecutive since $t,s$ delimit them on $U$.
For $i+j\ge1$ the final ratio is at most
$(1+\max(p,q))/(1+p+q)$. This holds when $i+j=1$.
For $i+j>1$ it is the average of the preceding ratios at
$(i-1,j),(i,j-1)$ with weights $p+i,q+j$, taking missing
ratios zero, by Pascal's identity. By \eqref{eq:S1} on the exterior
the same bound applies to the probability that any such
candidate separates.

An internal candidate $(i,j)=(0,0)$ excludes all others. If all
rows have sides of sizes at least $p,q$ respectively, it must
be the exact swap of $s,t$. This is impossible at the marked
displacement, since it would give $2s=2t$. At a second fixed
displacement the change determines $2(s-t)$. Thus there are
at most two choices of the ordered pair, using cyclicity and
difference uniqueness.

\claim{Three consequences}
\begin{enumerate}
\item In a crossing family of sizes at least $(2,3)$, mark the
$(2,3)$ rows of one displacement. If these are all rows of
that size, at least $1/3$ of the marked image probability is
uncovered by separations before allowing for multiplicity.
Thus \eqref{eq:S1} holds with marked costs increased by the factor
$1+1/9$. If the other rows of size $(2,3)$ have a second common
displacement, at most two of six swaps per marked row can be
internal. The same proof gives the factor $1+2/27$.
\item In a crossing family with both sides nonempty, suppose
that each row either has sizes $(2,2)$ or has at least three
positions on one side. Suppose the $(2,2)$ rows comprise
$l$ marked and $v$ unmarked, each group with its own common
displacement. An internal separation must be an exact swap
since neither side can then exceed two. Each unmarked row
is such a swap of at most two marked rows, by the doubled
difference argument in reverse. Thus the probability of
no separation is at least $(l-2v/4)(1-3/5)/(6\cdot2)$.
Only sizes $(2,2)$ have $R(p,q)>5/16$, so
\[
       \F\le5/16+(l+v)/96-(5/16)(l-v/2)/30=5/16+v/64 . \tag{S4}\label{eq:S4}
\]
\item For use in conditioning, $R(p,q)\le1/2$ on nonempty
support and $R(p,q)\le3/8$ at support at least three, by
central binomial ratios. A crossing family with support at
least two still has mass at most $3/8$ if opposite $(1,1)$
rows are impossible. Indeed a row $x-y$ forces the reversed
signs in all others. Strip them and use the nonempty bound
to get $1/4+(1/4)(1/2)$. A row with an empty side excludes
all others.
\end{enumerate}

\subsection{No rows of rank one or two}
Consider balanced rows of rank at least three. Put
$C_k=\C{2k}k$, $a_k=m_k/C_k$, $h=1-\sum_{k\ge3}a_k$.
Use images at ranks three and four simultaneously.
Give each rank-three image weight one and each rank-four image
weight $w\in[0,1]$. In an order with no separation, the total
weight is at most two plus half the sum of outer weights over
strictly nested pairs. Indeed each image except the final two
strictly contains at least two others, so the two half charges
cover its entire weight. Thus $2h$ is at least
the mean image weight after deducting the weights of images
occurring with a separation and the half charges for nesting.
We may include nested pairs also in orders with a separation.

Fix one image and its $s,t$. A separated row $(P',Q')$ or
one with strictly nested image must have
\[
                  P'\cap Q=\{t\},\qquad Q'\cap P=\{s\}.
\]
The other signs on $U$ agree with the first row wherever used.
Hence between these candidates both crossings survive on
deleting $U$. Put $p=|P'\setminus U|$, $q=|Q'\setminus U|$.
By separation on the remaining labels the sum of
$1/\binom{p+q}p$ over candidates is at most one.

The conditional probability of separation of such a candidate
is $C_k/\binom{2k+p+q}{k+p}$. Interleave the first $k$ support
labels with the $p$ new positive letters, and likewise on the
other side. For strict nesting the probability has an additional
factor $pq/((k+p)(k+q))$. The open interval between the outer
endpoints contains no label of $U$. Both inner endpoints are
therefore new. Interchanging them gives the preceding
interleaving with the last label in the first part and the first
in the second part both new.

When $p+q>0$ the total cost of these deductions, relative to
the fixed outer weight, is at most $1-g_k$ with
\[
                g_3=\frac{23}{56},\qquad g_4=\frac{13}{30}.
\]
Indeed for $0\le p,q\le3$ with $p+q>0$ direct substitution gives
\[
 \frac{C_k\binom{p+q}p}{\binom{2k+p+q}{k+p}}
      \left(1+\frac{pq}{2(k+p)(k+q)}\right)\le 1-g_k .
\]
These are all cases for strict nesting since each candidate
uses at least one sign of each kind on $U$. Otherwise omit the
parenthesis. The remaining ratio is at most $(k+1)/(2k+1)$
for $p+q\ge1$, by \eqref{eq:S3}. Each next value is a convex
combination of its two predecessors, starting with this bound
when $p+q=1$. Sum against the separation costs above.

An internal candidate $p=q=0$ excludes all others. An internal
separation at equal rank would give an exact swap of signs
and hence $2s=2t$. The only exception to the preceding estimate
is therefore a rank-three separation internal to a rank-four
image. Its extra cost is $w g_4$.

Fix the separated rank-three row, including its relative order.
The inversion endpoints of a rank-four image containing it must
be the two central members $t,s$ of this separation. The
rank-four row consists of the separated row with those signs
interchanged, together with one new positive and one new negative
letter. These new letters have prescribed nonzero difference
$2(t-s)$, determining them uniquely. Indeed all unordered pair
sums are distinct by validity and injective doubling.

The new positive letter must occur before $t$ and the negative
one after $s$. Conditional on the separation order there are
$8\cdot7$ interleavings of the new letters and only $3\cdot3$
favorable ones. Thus the extra charge in expectation is at most
$w g_4(9/56)a_3$. Consequently
\[
        h\ \ge\
        \left(\frac{23}{112}-\frac9{56}\frac{13}{60}w\right)a_3
                     + \frac{13}{60}w a_4 .
\]
Put $w=210/949$. Then $a_3,a_4$ with their respective enlarged
coefficients, plus $\sum_{k\ge5}a_k$, sum to at most one.
The contributions to $\F$ per unit of that budget are at most
\[
 \frac{5/16}{1+23/112-(9/56)(13/60)w}
    =\frac{35/128}{1+(13/60)w}
    =\frac{2555}{9792}
\]
at ranks three and four, and at most $C_5/4^5=63/256$ thereafter
by consecutive ratios. This gives \eqref{eq:S2} when $m_2=0$.

\subsection{Conditioning on rank-two rows}
Suppose $m_1=0$ and $j=m_2\ge1$. We have shown $j\le3$.
Their union of supports is a core of $b_0$ labels. A label used $s$
times contributes at most $\lfloor s^2/4\rfloor=s-1$ directed
crossings, as $1\le s\le3$. Hence $b_0\le4j-j(j-1)\le6$.

Record a sign assignment by its positive set $T$ on the core.
Let $V$ consist of the assignments with $P\not\subseteq T$
and $Q\cap T\ne\varnothing$ for all rank-two rows. For each
further row retain those assignments agreeing with its signs
wherever it uses the core. They belong to $V$ by crossing in both directions. At any one
assignment delete the core from the retained rows. Both
crossings survive. The conditional mass $\mu(T)$ is the sum
of $2^{-p-q}$ over their residual sizes $(p,q)$, so
\[
               \F=j/16+2^{-b_0}\sum_{T\in V}\mu(T).
\]
If all residual supports are nonempty then $\mu(T)\le1/2$.
The costs $1/\binom{p+q}p$ sum to at most one by separating
the signs in a uniform ordering, and the ratio of mass to
cost is at most $1/2$.

\claim{Four or five labels}
For this paragraph and the next one on six labels suppose $j\ge2$.
On identical support two rank-two rows must be reverses, since
swapping just two signs would give equal doubles. A third rank-two
row crossing both must use all four positions. Thus at $b_0=4$ we
have $j=2$ and $|V|=4$, since each pair of signs must be mixed.
This gives $\F\le2/16+4/32=1/4$.

Call assignments adjacent if they differ on one position.
For $b_0=5$ adjacent assignments have combined mass at most $3/4$,
as we now show. If $\mu(T)>3/8$ then
either a residual singleton occurs or two opposite residual
rows $x-y,y-x$ occur. Indeed at support at least three the
ratio is at most $3/8$. An empty side excludes all others,
and in the presence of $x-y$ one can strip the reversed signs
from the rest to get at most $1/4+(1/4)(1/2)$ unless the
reverse itself occurs.

A singleton uses the whole core. At a neighboring assignment one core sign flips, leaving
at most one crossing on the core. The other direction forces
the opposite exterior sign at the singleton label.
Another singleton would give equal doubles by subtracting
the rows. Thus the neighbor has mass at most $(1/2)(1/2)$.
For opposite residual rows the two omitted core labels differ,
again by injective doubling. At most one survives the flip.
Any other row needs both $x,y$ with the same prescribed sign,
since only one direction of crossing can occur on the core.
Such a row cannot coexist with a survivor. Again the neighbor
has mass at most $1/4$.

Write $ab-cd$ for positive $a,b$ and negative $c,d$. Up to
permutation and global reversal the possibilities on five
labels are as follows. In each list an assignment is given
by its positive letters.
\[
\begin{array}{c|l}
\text{rows after }ab-cd&V\\\hline
 ce-ad & d,de,\ ac,acd,\ ad,ade,\ cd,bcd,\ bd,bde\\
 cd-ae & de,ce,bde,bce,ad,ade,ac,ace\\
 ac-be,\ bd-ae & de,ade,\ ce,bce,\ cde\\
 ac-be,\ de-ab & bd,bc,bcd,bce
\end{array}
\]
These lists can be read by checking the two conditions defining $V$
on the $32$ assignments. For $j=2$ the three shared positions have two or three sign
changes. For $j=3$ the omitted labels are distinct, leaving
two common positions $a,b$. The three sign patterns there
must differ since each pair has just one more common label.
Normalize them to $++,+-,-+$ or $++,+-,--$. Crossings force
the indicated other signs after interchanging $c,d$ if needed.
The first list pairs consecutively into five adjacent pairs.
The third gives two pairs and one single. Thus the four bounds
for $\sum\mu(T)$ are $15/4,4,2,2$ respectively, as needed.

\claim{Six labels}
A row of rank three supported entirely on the core occupies one entire assignment
$T$ of size three with mass one. It forbids every other
assignment contained in $T$, by crossing. No two such rows
share a positive pair, since their omitted positive letters
would have equal doubles. Thus if each such $T$ contains a
two-element member of $V$, we have
\[
                       \sum_{T\in V}\mu(T)\le |V|/2 .
\]
Indeed pair each internal row with a different forbidden
assignment, and use $1/2$ on the remainder.

At $j=2$ the two rows share just two letters and have form
$ac-bd,be-af$. Fix the signs on $a,b$. In each of the four
cases the constraints on $T$ fix exactly two more signs,
making two positives and two negatives, and leave the other
two free. Thus $|V|=16$ and every triple has the required
two-element subset. This gives $\F\le2/16+8/64=1/4$.

At $j=3$ equality holds in the directed crossing count.
Every shared letter has both signs, and each pair of rows
has exactly two opposite signs, one in each direction.
Let $r$ count the letters used three times, and $r_i$ those
whose exceptional sign occurs in row $i$. There are also $r$
letters used once, by counting the twelve incidences. Rows $i,j$ alone use exactly $2-r_i-r_j$
letters together, and row $i$ has $r_i$ letters to itself.
Hence $0\le r\le3$. If two exceptional signs belong to one
row then $r=2$, these signs are opposite, and the other
two rows differ only by a swap on their two shared remaining
letters. This contradicts injective doubling.

Otherwise the $r$ exceptional signs are on different rows
and all agree, since any two must supply opposite directions
of crossing. Take them positive. The shared pairs and the
balance of each row now determine all signs up to relabeling.
The lists from the two crossing tests defining $V$ are
\[
\begin{array}{c|l|l}
 r &\text{rows}&V\\\hline
 0&ac-bd,\ be-af,\ df-ce&bcf,ade\\
 1&ad-bc,\ be-af,\ cf-ae&ac,ab,ace,abf,abc\\
 2&ae-bc,\ bf-ad,\ cd-ab&bd,ac,ab,bde,acf,abd,abc\\
 3&ad-bc,\ be-ac,\ cf-ab&bc,ac,ab,bcd,ace,abf,abc
\end{array}
\]
At $r=0$ the two assignments cost at most two together.
In every other list each triple has the required subset.
Thus $\sum\mu(T)\le7/2$ and $\F\le3/16+7/128<1/4$.

\subsection{One rank-two row and nine assignments}
Suppose now $m_1=0$ and $m_2=1$. Denote the sole row of rank
two by $ab-cd$. Use the conditioning above with $b_0=4$.
A compatible row needs a positive sign at $c$ or $d$ and a negative
sign at $a$ or $b$. Thus only nine assignments matter. Describe
each by its set of positive positions.
\[
 \begin{array}{c|c|c}
 \text{location}&\text{positive positions}&\text{number}\\\hline
 \text{center}&\{c,d\}&1\\
 \text{corners}&\text{one of }\{a,b\}\text{ and one of }\{c,d\}&4\\
 \text{edges}&\{c\},\{d\},\{a,c,d\},\{b,c,d\}&4
 \end{array}
\]
Each edge is adjacent in one sign to the center and two corners.
In cyclic order the corners are $ac,bc,bd,ad$, with edges
$c,bcd,d,acd$ between successive corners.

Types of original rank-three rows are indexed here by the number
of positions they use on the core.
\begin{itemize}
\item Type A uses two, one of each sign. Its residual size is
$(2,2)$. It occurs at one corner, the two edges meeting there
and the center. Denote by $a_i$ its count at corner $i$.
At that corner all such rows have one residual displacement,
so $a_i\le3$ by the
rank-two graph lemma.
At the center all of them cross, so $\sum_i a_i\le6$ by the
permutation bound \eqref{eq:S1}.
\item Type B uses three. It occurs at one edge, and at the center
or at one of the two corners meeting that edge. Its size after
deletion is $(2,1)$ at an edge of one positive sign, $(1,2)$ at
an edge of three. Write $t_i,t_0,u_e$ for counts at the corners,
center and edges. Thus $\sum_e u_e=\sum_i t_i+t_0$.
\item Type C uses four, two of each sign. It occurs only at
one corner or the center and has residual size $(1,1)$.
A given assignment admits at most one by difference uniqueness.
\item The remaining type uses four with signs $1,3$ or $3,1$.
It has an empty residual side, excluding all others at that edge,
and gives mass $1/4$.
\end{itemize}
All original rows of rank at least four have residual support
at least four. At the center and corners both residual sides
have size at least two. At edges one side has size at least
three and the other at least one.

\claim{Local weights}
At each of the nine assignments use the weight $w=32\mu-10$,
with $\mu=\mu(T)$ as above.
The bound $w\le2$ always holds, since at residual size $(1,1)$
the core pattern is fixed, so the displacement is fixed
and the reverse is impossible.

If C occurs, every other row uses its two reversed positions.
There is at most one compatible A of each given residual
displacement, since after stripping the forced positions it
has size $(1,1)$. If any B occurs, it uses both of the
reversed positions and has a singleton side. No further row
can cross it after using those same positions, so there is just
one B and no A. If neither A nor B occurs then $w\le1$.
Indeed stripping the reversed positions in all other rows
leaves support at least two, with $(1,1)$ only from a rank-four
row using the whole core, hence of fixed displacement. This gives
$\mu\le1/4+(1/4)(3/8)=11/32$.

Suppose C is absent and B occurs $t$ times at an assignment.
If both orientations of B occur the two singleton sides must
coincide by crossing. No third row can use that label with both
signs. Thus $t=2$ and $\mu=1/4$. Otherwise assume the sizes are
$(2,1)$, reversing all signs if necessary. The $t$ negative
positions are distinct, and each occurs positively in all other
rows. Thus $t\le3$, and three such rows would each add the other
two singleton labels. In particular their residual displacements must
all differ, by injective doubling. At a corner the fixed $(2,1)$
orientation has just one possible core pattern, and at the center
at most two. Hence $t_i,t_0\le2$. At every assignment
\[
                            w\le t-1 \tag{S5}\label{eq:S5}
\]
in this case. Indeed at $t=3$ the bound is immediate. At $t=1$
strip the fixed positive from all other rows. Their support is
at least three, giving $\mu\le1/8+(1/2)(3/8)=5/16$.
At $t=2$ strip the two positives. The remaining support is at
least two, with $(1,1)$ possible only from rank four using the
entire core with three of one sign and one of the other.
Its reverse is impossible. Thus
$\mu\le1/4+(1/4)(3/8)=11/32$. Moreover there is at most one A
in this last case, since every A must have exactly the two fixed
positives and two such rows could not cross.

If neither C nor B occurs at a corner $i$, apply \eqref{eq:S4} marking
all residual $(2,2)$ rows from rank four. These use the whole
core. All other $(2,2)$ rows are the $a_i$ copies of A with
a common residual displacement. Thus $w_i\le a_i/2$.
At an edge $e=ij$ with no B and no empty side only A gives
$(2,2)$ rows. Mark the larger group from one corner. This gives
$w_e\le\min(a_i,a_j)/2$, also true with an empty side.

\claim{Summing the nine weights}
The preceding bounds imply
\[
 \begin{split}
 w_i+(a_i+t_i)/2&\le5/2+\tfrac12\one_{a_i=3},\\
 w_0+t_0/2&\le2+\tfrac12\epsilon,\\
 w_e&\le\min(a_i,a_j)/2+u_e/2+\tfrac12\one_{u_e=3},
 \end{split} \tag{S6}\label{eq:S6}
\]
where $\epsilon=1$ only if C and one B occur at the center,
and zero otherwise.

For the first line with C, $a_i+t_i\le1$. With B alone use
\eqref{eq:S5} and $a_i\le1$ if $t_i=2$. With neither, use $a_i\le3$.
For the center, \eqref{eq:S5} handles $t_0=1,2$ without C. With C the
only positive $t_0$ possible is one. For the edge use \eqref{eq:S5}
or the bound just above \eqref{eq:S6}.

The last extra term in \eqref{eq:S6} can be removed in the sum.
Indeed if $u_e=3$, reverse signs to give that edge one positive
core position. Every B there uses that position positively.
Their exterior positives are the three pairs on their three
singleton negatives. They have no common positive position
outside the core. Neither incident corner can have C, since
its singleton exterior negative would have to meet all three
pairs, the core positive being common to the corner and edge.
Also $a_i=a_j=0$ since A would need three positive positions
outside. The three B rows have different residual displacements so use
all three possible core patterns. Each incident corner therefore
has a B meeting this edge. It has at most one B of that orientation.
Indeed any such row has the same core pattern there, hence also
occurs at that edge with the same residual displacement as an
existing B. This is impossible for a further row. If the corner
has an opposite one the weight is $-2$.
Thus $w_i+t_i/2\le1/2$ at either corner, with slack two in \eqref{eq:S6}.
A corner is incident to only two edges, so this covers
the extra terms.

If $\epsilon=1$, all $a_i=0$. A corner with $t_i=0$ gives spare
weight at least $3/2$, using $w_i\le1$ when C occurs alone.
One with $t_i=2$ gives spare weight at least $1/2$ by \eqref{eq:S5}.
If all $t_i=1$ then $\sum_e u_e=5$. Some $u_e$ is odd.
At $u_e=1$ the third line has slack at least $1/2$, and at
$u_e=3$ there is already excess slack at its corners. This
pays the center exception in all cases. When an edge has three
B rows the slack described above suffices for both corrections.

Finally
\[
 \tfrac12\sum_{e=ij}\min(a_i,a_j)
          =\tfrac12\sum_i a_i-\tfrac14\sum_{e=ij}|a_i-a_j| .
\]
The variation on the cycle is at least twice the range.
Since $\sum_i a_i\le6$, if any $a_i=3$ then at most two equal
three and the minimum is at most one. Thus the variation term
pays all corner extras. Combining \eqref{eq:S6} using
$\sum_e u_e=t_0+\sum_i t_i$ proves $\sum w\le4(5/2)+2=12$.
Hence the total mass is at most
\[
                 \frac1{16}+\frac{9\cdot10+12}{16\cdot32}
                          =\frac{67}{256},
\]
proving \eqref{eq:S2} in the remaining case.

\subsection{Finishing the row bounds}
For arbitrary positive ranks at nonzero displacement, proceed by
induction on the number of labels. In the absence of a singleton
use \eqref{eq:S2}. Otherwise strip the reversed singleton positions from
all other rows. The residual rows have positive rank at twice the
displacement, nonzero by injective doubling on the two singleton
labels. Thus their contribution is less than $(1/4)(1/3)$ and
$\F<1/4+1/12=1/3$. A zero displacement allows no nonempty
balanced row by subset uniqueness.

For $p=q+1,\ q\ge1$, the rows of sizes $(2,1)$ have distinct
negative labels and each contains the other negative labels
positively. Three would therefore give equal doubles of distinct
labels. With two such rows, they have form
\[
               \{j,p'\}-\{i\},\qquad \{i,q'\}-\{j\}.
\]
All four labels are distinct since $p'=q'$ would give $2i=2j$.
Other rows must use $i,j$ positively and $p',q'$ negatively.
Strip these four positions to leave nonempty support, giving
$\F\le1/4+(1/16)(1/2)=9/32$.
With one small row, strip its negative label from all other
positives to leave balanced rows of rank at least two at a
fixed displacement. This gives $\F\le1/8+B/2\le9/32$.
With none, reverse signs and use the factor $1+1/9$ above,
giving $\F\le\max\{(5/16)/(1+1/9),35/128\}=9/32$ by
consecutive binomial ratios. This proves the row bounds.\done

%% file: centers.tex
\section{The number of arrows at a center}\label{sec:centers}
\markboth{\thesection.\enspace Size of a center}{}
For the rest of the proof of Theorem~\ref{thm:base}, suppose for a contradiction that neither basic form holds. By Section
\ref{sec:path} there are no four consecutive distinct labels
at a center. Recall that every center with at least two arrows
lies outside $A$.

\begin{lemma}[Components at a large center]\label{lem:center}
A center has at most six arrows. If it has
six, they consist of $p$ paths of two edges and $6-2p$ isolated
arrows, with $p\le2$. An isolated arrow here means a component
that is a path of one edge.
\end{lemma}

\noindent\textit{Proof.}\enspace Translate the center to zero and write $r$ for its size. Any
cycle has length at most three and sum zero by doubling.
A cycle of length $l$ with $r\ge2l$ is impossible. Delete it and
split $l$ other original output occurrences, leaving a repeated
rival. Thus for $r\ge6$ only paths of at most two edges remain.

No path with an edge can then end at the involution $\eta$.
Indeed translate $\eta$ to zero. Sums of the $2^{n-1}$ subsets
of the other translated labels are distinct, by padding with
zeros. Two must agree modulo $M/2$, so differ by $\eta$ upstairs.
If their sizes differ, adjoin two copies of the translated
predecessor of $\eta$ to the smaller subset. This changes its
sum by $\eta$. Pad with zeros to rival the larger subset with
zero appended. For equal sizes choose any other original output
away from $\eta$. Complement both subsets in the nonzero labels
if needed to ensure one contains that translated output. Split
it into two copies of its translated predecessor. The sum changes
by $\eta$ and length increases by one, again giving a rival.
Return to the translation with center zero.

Suppose $r\ge7$, or $r=6$ with three two-edge paths. If $r\ge7$
and there is an isolated arrow, choose it as $g\to2g$. Otherwise
take the last arrow of a two-edge path. In all cases $4g$ is
nonzero and absent. The order of $g$ is at least five.
If $r\ge7$, at least six outputs lie outside $\{g,2g\}$.
Indeed in the absence of isolated arrows $r$ is even.

\subsection{The deficit of short gaps}
On $E=A\setminus\{g,2g\}$ mark every $S\subseteq E$ at
$\s(S)-|S|g$. Again these marks are distinct by padding with $g$.
Take successors in each occupied coset of $\langle g\rangle$
in steps of $g$. If $T$ follows $S$, write $m$ for the positive
gap, using the full order for a singleton coset, and $d=|T|-|S|$.
Since $\sum m\le M<4\cdot 2^{n-2}$,
\[
           2^{2-n}\sum(5-m)_+>1,\qquad
           \s(T)-\s(S)=(m+d)g . \tag{C1}\label{eq:C1}
\]
Here $u_+=\max(u,0)$. For $m\le4$ the endpoints differ and
$d\le m-2$. Otherwise $3+m+d$ can be paid with $2+d$ coins valued
one or two, giving with $S$ a rival for $T$ with both anchors.
If $m=1$ the reverse amount $2-d$ is payable by $2-d$ ones,
so $m\ge2$.

Put $P=S\setminus T$, $Q=T\setminus S$ and call the reduced move
$P\to Q$ a rule, with $p=|P|,q=|Q|$. Its mass $2^{-p-q}$ bounds
its fraction of sources. Write $\mu$ for the sum of masses over
a family. We will compare rules even at different gaps and gains
using the following identity in sum and length,
\[
                 m(2g)+P=(m-d)g+Q. \tag{C2}\label{eq:C2}
\]
The coefficients count occurrences of the anchors. Any nonzero
integer relation of sum and length zero must have a coefficient
at least two and another at most $-2$. Otherwise adding it or
its negative to the full inventory produces a different word.
Thus if subtracting two identities \eqref{eq:C2} for distinct rules
leaves anchor coefficients of magnitude at most one, the rules
cross both ways.

\subsection{Gaps paid by splitting}
Consider first $m=2$, or $m=3$ with $d\le0$, or $m=4$ with
$d\le-1$. The word
\[
                       T+(E\setminus S)+(3-m-d)g
\]
has sum $\s(A)$ and is short by $m-1$ letters, with the last
term denoting that many copies of $g$. It cannot permit $m-1$
splits, since the last split leaves a repetition.

When $r\ge7$, let $K$ be the set of outputs in $E$, $k=|K|$,
$u=|K\setminus S|$ and $v=|K\cap T|$. Even when the two parts
use the same label, the two copies permit separate splits.
Thus $u+v\le m-2$, so $5-m\le(3/2-u)_++(3/2-v)_+$.
Taking successors permutes the masks. Therefore the contribution
of these gaps to \eqref{eq:C1} is at most
\[
       2\,\E(3/2-|K\cap S|)_+
        =\frac{3+k}{2^k}\le\frac9{64}\qquad(k\ge6).
\]

When $r=6$ with three paths, denote the labels of the paths by
$x,2x,4x$, $y,2y,4y$ and $z,2z,4z$, with $g=2x$. Set
\[
           K=\{2y,4y,2z,4z\},\qquad H=\{4y,4z\}.
\]
An occurrence of $2y$ or $2z$ can split once and an occurrence
in $H$ can split three times by further splitting both copies.
Write $a(W)$ for the sum of these capacities over occurrences
from $K$ in $W$. As the anchor copies of $g$ also split once,
\[
              a(T)+a(E\setminus S)\ \le\ 2m+d-5. \tag{C3}\label{eq:C3}
\]
A label in $P$ contributes zero on the left, a label in $Q$
twice its capacity, and every other label its capacity.

Thus $m=2$ is impossible. At $m=3$ there remain $d=-1,0$.
In either case $Q$ misses $K$.
\begin{itemize}
\item For $d=-1$, $P$ contains all of $K$. The squarefree word
$Q+K$ has the sum of $P+K+(4x)$, where $(4x)$ is one label.
The latter is longer by two. Carry the two copies of $2y$ to
$4y$ and the two copies of $2z$ to $4z$. This gives a repeated
rival of the same length.
\item For $d=0$, $P$ contains at least one of $2y,2z$.
The squarefree word $Q+K+(2x)$ has the sum of
$P+K+(2x)+(4x)+(2x)$, again longer by two. Carry the two copies
of $2x$ and one duplicated label among $2y,2z$. The resulting
word contains two copies of $4x$, again impossible.
\end{itemize}

At $m=4$, $d=-j<0$, \eqref{eq:C3} forces $1\le j\le3$ and $H\subseteq P$.
Write $\mathcal N_j$ for these rules. Subtracting \eqref{eq:C2} shows the
rules in $\mathcal N_1\cup\mathcal N_2$ cross both ways, and likewise in $\mathcal N_3$.
Strip $H$ from the removals of $\mathcal N_1\cup\mathcal N_2$. In $\mathcal N_1$ the
residual rules have one more addition than removal. In $\mathcal N_2$
at least one of $2y,2z$ is still removed by \eqref{eq:C3}. In $\mathcal N_3$ all
of $K$ can be stripped by \eqref{eq:C3}, again leaving one more addition
than removal. The nonempty bound after stripping yields
\[
           \mu(\mathcal N_1\cup\mathcal N_2)+\mu(\mathcal N_3)\le1/8+1/32=5/32.
\]
Thus in both cases the gaps considered so far contribute
at most $5/32$.

\subsection{The four remaining families}
Use all disjoint rules on $E$ satisfying \eqref{eq:C2} at the following
gaps and gains. Their indicated weighted masses bound the
remaining contributions to \eqref{eq:C1}.
\[
\begin{array}{c|rrrr}
          &m&d&m-d&\text{weight}\\\hline
   \mathcal B &4&0&4&1\\
   \mathcal C &3&1&2&2\\
   \mathcal D &4&1&3&1\\
   \mathcal F &4&2&2&1
\end{array}
\qquad \mathcal R=\mathcal C\cup\mathcal D\cup\mathcal F .
\]
Write $w=2\mu(\mathcal C)+\mu(\mathcal D)+\mu(\mathcal F)$. The rules of $\mathcal R$ cross
pairwise by subtraction. Subtracting a $\mathcal B$ relation from one
in $\mathcal R$ leaves anchor coefficients $m-4$ at $2g$ and $4-(m-d)$
at $g$, both at least $-1$. Thus every $\mathcal R$ addition set meets
every $\mathcal B$ removal set. For $\mathcal D$ the crossing also holds the
other way.

If $\mathcal B$ contains $i\to j$, strip $i$ from all $\mathcal R$ additions.
The remaining $\mathcal C$ rules are balanced with $p\ge1$ since $4g$
is absent. The $\mathcal D$ rules remove $j$ and the $\mathcal F$ rules have
one more addition than removal. The ratios in \eqref{eq:S1}, doubled
on $\mathcal C$, are at most one. Hence $w\le1/2$. By Section~\ref{sec:rows}
we have $\mu(\mathcal B)<1/3$ at $4g\ne0$, contradicting \eqref{eq:C1} since
$5/32+1/3+1/2<1$.

Otherwise $\mu(\mathcal B)\le67/256$. We show $w\le135/232$.
At most two $\mathcal C$ rules have sizes $(1,2)$ by the gain-one bound.

\claim{None of these small rules} A rule with no removals excludes
all others and has weighted mass at most $1/2$, since a $\mathcal C$
rule with no removals would add $4g$. If a $\mathcal D$ or $\mathcal F$ rule
has a single removal, it contributes at most $1/8$. Strip that
label from every other addition set. All remaining rules had at
least one removal by crossing. The $\mathcal C$ rules become balanced with
at least two removals, so all weighted ratios are at most $3/4$.
Thus $w\le1/8+3/8$.

Otherwise mark all $\mathcal C$ rules of sizes $(2,3)$. Other rules of
these sizes lie in $\mathcal D$ at a second common displacement.
By the mixed factor $1+2/27$ from Section~\ref{sec:rows}, the
maximum weighted ratio to the resulting costs is
\[
                   \max\{(5/8)/(1+2/27),35/64\}=135/232.
\]
Here $35/64=2R(3,4)$ bounds the unmarked ratios.

\claim{Two small rules} They have form $i\to\{j,b\}$ and
$j\to\{i,c\}$ with four distinct labels. Every other rule adds
$i,j$ and removes $b,c$. After stripping these positions the
weighted ratios are at most one since a residual $\mathcal C$ rule still
has one more addition than removal. This gives $w\le1/2+1/16$.

\claim{One small rule} Say it is $i\to\{b,c\}$. Every other
rule adds $i$ and removes $b$ or $c$. Assign each to one of these
two classes, breaking ties arbitrarily. In each class strip $i$
and its fixed removal. Crossing is preserved within the class
and all gains are unchanged. The residual $\mathcal C$ rules have at
least one removal, and have a common displacement within the class.

Each stripped class has weighted mass at most $5/8$. With no
residual $\mathcal C$ rule of sizes $(1,2)$, use \eqref{eq:S1} directly. Even
$\mathcal D,\mathcal F$ rules with zero removals have ratio at most $1/2$.
Two such small $\mathcal C$ rules give the same $9/16$ bound by
stripping four positions as above. With exactly one, strip
its removal from all other additions. By crossing those other
rules have at least one removal and all remaining ratios are
at most $3/4$, since any other $\mathcal C$ rule becomes balanced of
rank at least two. This gives $1/4+(1/2)(3/4)=5/8$. Restoring
both classes gives $w\le1/4+2(5/8)/4=9/16$.

Consequently the left side of \eqref{eq:C1} is at most
\[
               \frac5{32}+\frac{67}{256}+\frac{135}{232}
                   =\frac{7423}{7424}<1 .
\]
The contradiction proves the center lemma.\done

%% file: domains.tex
\section{Domains of different centers}\label{sec:domains}
\markboth{\thesection.\enspace Intersections of domains}{}
Recall the domain $D_c=\{x\in A:2x-c\in A\}$. Two different
domains share at most one label. Indeed their outputs at a shared
input differ by a fixed nonzero amount, determining both outputs,
then the input. We need the following stronger restriction.

\begin{lemma}[Intersection of domains]\label{lem:domains}
Every label belongs to at most three domains
of size at least three. A domain of size at least four is disjoint
from every other domain of size at least three.
\end{lemma}

\subsection{A mixed estimate}
Here we write a rule as $P-Q$, using gain $|P|-|Q|$ and
displacement $\s(P)-\s(Q)$, with positive positions added.
In a crossing family of gains one and two,
assume that no gain-one rule is a positive singleton. Suppose the
rules of sizes $(|P|,|Q|)=(2,1)$ use at most two displacements.
Then total mass is at most $5/16$.

Indeed three $(2,1)$ rules would have distinct negative labels
and each would add the other two. Their three displacements would
be distinct by injective doubling. With no $(2,1)$ rule the
binomial bound is $5/16$ for gain one and $1/4$ for gain two,
by consecutive ratios. With one such rule, strip its negative
label from every other positive set. The residual balanced rules
have rank at least two on each side. The residual gain-one rules
have at least one negative label by crossing before stripping.
Thus the bound is $1/8+(1/2)(3/8)=5/16$.

With two such rules write them as
$\{j,u\}-\{i\}$ and $\{i,v\}-\{j\}$. Every other rule adds
$i,j$ and removes $u,v$. These last labels may agree. Remove
the three or four fixed positions. The residual rules have
nonempty support. Indeed with three positions a zero residual
would be a third $(2,1)$ rule, and with four it would have
original gain zero. The bound is $1/4+(1/8)(1/2)=5/16$.

\subsection{Packing in a common exterior}

Suppose two domains of size at least three share an input label. Translate
that label to zero and denote the centers in these coordinates
by $-v,-z$. Then $v,z\in A$ are distinct and nonzero. A center
at zero has no other arrow by pair uniqueness. Also $v+z\ne0$
by the same uniqueness.

For $w=v,z$ put
\[
       U_w=\{2x+w:x\in D_{-w}\}\setminus\{w\},\qquad
       g_w=|U_w|=|D_{-w}|-1 .
\]
The next step at $w$ exists precisely when $3w\in A$, in which
case $3w\in U_w$. Write $[W]=(\s(W),|W|\bmod2)$ in
$\Gamma=(\Z/M)\times(\Z/2)$ and $B=\{[C]:C\subseteq A\}$.
Take
\[
 H_w=\{[C]-[w]: C\subseteq A\setminus\{w\},\ C\cap U_w\ne\varnothing\},
 \qquad X^*=[A]-X.
\]
Write $\mu(X)=|X|/N$ for these sets. We have $|B|=N$ by padding
a shorter subset with pairs of zeros. The four sets $H_v,H_v^*,
H_z,H_z^*$ lie in the exterior of $B$, of normalized size $(2M-N)/N<1$, and
\[
                b_w=\mu(H_w)=\tfrac12(1-2^{-g_w}) .
\]
Indeed a point $[C]-[w]$ has a repeated representative of length
$|C|+1$ by replacing some $2x+w\in C\cap U_w$ with $x,x$. Its complement has a
repeated representative of length $n-|C|+1$ by adding $w$ to
$A\setminus C$. These are minimum lengths, since any saving is
at least two by parity and would give a rival to $A$ by padding.
Nor can either point be represented by a subset at that or
greater length, by padding the repeated word. The displayed
lengths and subset uniqueness also give the size formula.

Put $J=\mu(H_v\cap H_z)$ and let $\mathcal R$ be the mass of balanced
rules at $2(v-z)$ on $A\setminus\{v,z\}$. Then
\[
                           J\le\mathcal R/4<1/12.
\]
In fact $[C]-[v]=[D]-[z]$ gives equal lengths and
$\s(C)+z=\s(D)+v$. Both words must repeat. Thus $z\in C,v\in D$,
and removing them gives the rules above. Here we used $\F<1/3$ from Lemma~\ref{lem:rows}.
When there is no balanced singleton rule, \eqref{eq:S2} gives $J\le B_0/4$,
where $B_0=67/256$.

If four such domains share a label, the four corresponding
$H_w$ in this same exterior each have mass at least $3/8$.
Subtracting the six pair intersections from their total gives
a union of mass greater than $4(3/8)-6/12=1$, impossible.
This proves the first assertion.

Now assume $g_v\ge3,\ g_z\ge2$ in either order.
Set $L_w=\mu(H_w\cap H_w^*)$ and $K=\mu(H_v\cap H_z^*)$.
Subtracting pair intersections in the union bound gives
\[
      \tfrac{13}8\le2(b_v+b_z)<1+2J+L_v+L_z+2K , \tag{D1}\label{eq:D1}
\]
since one domain has size at least four and the other at least three.

\subsection{The self and cross intersections}
In a self intersection write $[C]-[w]=[D]+[w]$ with $w\notin C$
and $w\in D$. Minimum length gives $|C|=|D|$. Cancel common labels
in $C$ and $D\setminus\{w\}$. This gives a gain-one rule at $3w$
on $A\setminus\{w\}$. Hence $L_w$ is at most half the mass of
these rules, so
\[
             L_w\le1/4,\qquad L_w\le9/64\quad(3w\notin A). \tag{D2}\label{eq:D2}
\]
If $3w\in A$, every $[C]-[w]\in H_w$ with $3w\in C$ also lies in
$H_w^*$. Indeed take $D=(C\setminus\{3w\})\cup\{w\}$ and observe
that $A\setminus D$ contains $3w$.

In the cross intersection take $[C]-[v]=[D]+[z]$ with $v\notin C$,
$z\in D$. Then $|C|=|D|$ and $\s(C)-\s(D)=v+z$.
The signed entries at $v,z$ are zero or negative and determine
both masks there. Cancel common positions on the free labels to
get $P-Q$. The possible displacements are
\[
\begin{array}{c|c|c}
 \text{negative prescribed positions}&\text{gain}&\s(P)-\s(Q)\\\hline
 \varnothing&0&v+z\\
 v&1&2v+z\\
 z&1&v+2z\\
 v,z&2&2v+2z
\end{array}
\]
These rules cross on the free labels. Indeed before stripping,
all differences have gain zero and displacement $v+z$ and the
prescribed positions can never supply an opposite sign. Thus $K$
is at most one quarter of their total mass. Indeed the signed
pattern fixes both masks on the prescribed positions, and each
of the remaining used positions also fixes its membership in
$C$. This explains the powers of two in all these bounds.

The first row is impossible since $Q+v+z$ as a word is squarefree
and $P+0+0$ is repeated. If $3v\in A$, the second row is impossible
since $P+v$ is squarefree and $Q+3v+z$ has the same length and
sum but contains $z$. Here $3v$ denotes a single label. The last
row is also impossible by comparing $P+v$ to $Q+3v+z+z$.
There are symmetric exclusions at $3z\in A$.

If $y=v+2z\in A$, then $y\ne v,z$ by injective doubling and
$v+z\ne0$. For a self rule $P-Q$ at $3z$, compare $P+v$ to
$Q+y+z$. Only the latter contains $z$, so both words repeat.
Thus $v\in P,y\in Q$. Stripping these two positions and applying
the binomial bound $1/2$ at gain one gives
\[
                 y=v+2z\in A\quad\Longrightarrow\quad L_z\le1/16 .
 \tag{D3}\label{eq:D3}
\]

\claim{Neither next step exists}
If neither $3v$ nor $3z$ lies in $A$, both terms in \eqref{eq:D2} are at
most $9/64$. If neither gain-one displacement in the cross table
is a label, the mixed bound gives $K\le5/64$. Thus the right side
of \eqref{eq:D1} is at most
$1+1/6+18/64+10/64<13/8$.
If a gain-one displacement is a label, use \eqref{eq:D3} on the corresponding
side or its symmetric form. Now $K\le1/8$ by the general binomial
bound, and
$1+1/6+9/64+1/16+1/4<13/8$.

\claim{Both next steps exist}
Here $K=0$. In a direct intersection $[C]-[v]=[D]-[z]$ the mask
$C$ omits $3v$. Otherwise the point would also lie in $H_v^*$
by the observation after \eqref{eq:D2}, and its star would be in
$H_v\cap H_z^*$. If $3v=z$ this is already impossible since
$z\in C$. Otherwise $3v$ is a third prescribed position in $C$,
distinct from $v$ by injective doubling. In the balanced rules
from $C-D$ at displacement $2(v-z)$, this position has sign
zero or negative. Strip it. Crossing persists and no residual
is empty, since the original rules each have a positive position.
Thus $J\le(1/8)(1/2)=1/16$. Now \eqref{eq:D2} bounds the right side of
\eqref{eq:D1} by $1+1/8+1/4+1/4=13/8$, a contradiction.

\claim{Exactly one next step exists}
Let $3v\in A,3z\notin A$, interchanging the sides if needed.
Only the third row of the cross table remains. In \eqref{eq:D1} we may
replace $K$ by
\[
               K'=\mu((H_v\cap H_z^*)\setminus H_v^*).
\]
Indeed the intersection of $H_v\cup H_v^*$ with $H_z\cup H_z^*$
is covered by the two direct intersections of size $JN$ and
the two trimmed cross intersections of size $K'N$. In the
trimmed set $C$ omits $3v$ by the observation after \eqref{eq:D2}.

First let $y=v+2z\in A$. If $3v=z$, then $y=7v$. If $7v\ne0$,
the four labels $0,v,3v,7v$ are distinct, since $v+z\ne0$ and
doubling is injective. Translating by $v$ gives four consecutive
doubling labels, excluded by Lemma~\ref{lem:path}.
If $7v=0$, a direct intersection would give a balanced rule $P-Q$
on the free labels at $2(v-z)=-4v=z$. Then $P+0$ and $Q+z$
have the same sum and length, but the latter is squarefree
and only it contains $z$. Thus $J=0$. Using $K\le1/8$ and \eqref{eq:D3},
the right side of \eqref{eq:D1} is at most $1+1/4+1/16+1/4=25/16$.

Still assuming $y\in A$, we now have $3v\ne z$. Thus $3v$ is
a third fixed position in $C$. When stripped
from the rules with sign zero or negative, crossing persists, with
gain one or two. Therefore $K'\le1/16$ and the right side of \eqref{eq:D1}
is at most $1+1/6+1/4+1/16+1/8<13/8$ by \eqref{eq:D3}.

Now let $v+2z\notin A$. First suppose there is a singleton
\[
          2(v-z)=x-w,\qquad x,w\in A\setminus\{v,z\}. \tag{D4}\label{eq:D4}
\]
Compare a trimmed cross rule $P-Q$ at $v+2z$ using
\[
                         \s(P)+x=\s(Q)+3v+w .
\]
The left side cannot contain $3v$. Indeed $P$ omits $3v$ and
$x=3v$ would give $w=v+2z$. Thus it must repeat, so $x\in P$.
If $3v=z$, the other side can repeat only if $w\in Q$, since
$z$ is absent from both $P,Q$ and $w\ne z$. We get $K'\le1/32$
by stripping the two further fixed positions $x,w$ and using
the gain-one bound $1/2$. If $3v\ne z$, strip $x$ and $3v$
instead. The residual support is nonempty since a positive
singleton was excluded, so again $K'\le1/32$. Now the right
side of \eqref{eq:D1} is at most $1+1/6+1/4+9/64+1/16<13/8$.

Finally suppose \eqref{eq:D4} is absent, so $J\le B_0/4$. We bound the
untrimmed $K$ and $L_z$ together. Take the family of cross rules
$P-Q$ at $v+2z$ and the family of self rules $P'-Q'$ at $3z$.
They satisfy
\[
                   \s(P)+\s(Q')+z=\s(P')+\s(Q)+v .
\]
Only the left side contains $z$, so both words must repeat.
Whenever $v\notin P'$ this gives both crossings on the free
positions after stripping $v$. Therefore the cross rules and
the self rules with $v\notin P'$ form one mixed family of gain
one or two with no positive singleton and at most two
gain-one displacements. Its mass is at most $5/16$. The
remaining self rules, after stripping $v$ from $P'$, are
balanced at the nonzero displacement $3z-v$ and have mass at
most $1/3$. Accounting for the stripped position,
\[
       2K+L_z\le\tfrac12(5/16+1/6),\qquad
       1+2J+L_v+2K+L_z\le 1+B_0/2+1/4+\tfrac12(5/16+1/6)<13/8.
\]
This proves the domain lemma.\done

\subsection{Joint payments at two centers}
We next use two centers at once. The general counting criterion
below is applied only in the following ranges.

\begin{lemma}[Simultaneous centers]\label{lem:two}
A center of size six excludes a different
center of size $t$ in the indicated ranges,
\[
   \begin{array}{c|c}
       t& n\\\hline
       6&10\le n\le14\\
       5&10\le n\le12\\
       4&n=10 .
   \end{array}
\]
\end{lemma}

\noindent\textit{Proof.}\enspace Suppose the centers are $c,d$, with output sets $U,V$ of sizes
six and $t$. Each common output gives $2(a-b)=c-d$ for a pair
of inputs, hence there are at most two such outputs by cyclicity
and difference uniqueness. Write $s=|U\cap V|\le2$, so
$n\ge6+t-s$.

Work with sums and lengths in $G\times\Z$. Use brackets for
reduction modulo the subgroup generated by $\Lambda=(c+d,2)$.
This quotient has $2M$ elements, since there is a unique
representative of length zero or one in each class. Any occurrence
from $U$ can absorb $(c,1)$, meaning that splitting the output
into its two equal inputs adds this value. Similarly each
occurrence from $V$ can absorb $(d,1)$.

For a word $X$ count its occurrences from $U\setminus V$,
$V\setminus U$ and $U\cap V$ as $i,j,k$, respectively. Set
\[
 a(X)=\min\left(i+k,j+k,\left\lfloor
                      \frac{i+j+k}{2}\right\rfloor\right),\qquad
 \omega(X)=|X|+2a(X).
\]
For each integer $0\le q\le a(X)$ the word can absorb $q$ copies
of $\Lambda$. Indeed $\max(0,q-i)+\max(0,q-j)\le k$ allows
the two kinds of splits on disjoint occurrences. When $q>0$ the
result repeats.

At $(n,t)=(10,4)$ we may instead take $a(X)$ equal to the number
of occurrences from $V$. Indeed $D_c,D_d$ partition the labels
by the domain lemma. By the center lemma exactly two of the six
outputs in $U$ are again inputs at $c$, since the paths use
$12-p\le10$ labels and $p\le2$. Thus $D_d\subseteq U$. Every
output in $V$ absorbs a whole $\Lambda$ by itself, by splitting
at $d$ and then splitting one of the two new letters at $c$.

Retain pairs of words $X,Y$, in both orders, whenever both
scores $\omega$ are at least $L=\lfloor n/2\rfloor$, in the
following two constructions.
\begin{enumerate}
\item Take complementary subsets $D,\bar D$.
\item Split one output in $D\cap U$ and one in $\bar D\cap V$,
obtaining repeated words of values $D+(c,1)$ and $\bar D+(d,1)$.
\end{enumerate}

Any two retained representatives with equal image have equal
length. Otherwise write $X=X'+q\Lambda$ in sums and lengths,
$q\ge1$. With $Y$ the partner of $X$, we have $X+Y=A+e\Lambda$
for $e=0$ or $1$. Thus
\[
                     X'+Y+(q-e)\Lambda=A .
\]
The integer $\omega(X')+\omega(Y)$ is at least $2L$ and has
the parity of $n$, hence is at least $n$. Therefore
$a(X')+a(Y)\ge q-e$. Absorb $q-e$ copies to obtain a rival.
If $q=e$, the word $Y$ already repeats.

Write $B'$ for the images of retained subsets, and $H_c,H_d$
for those from the respective sides of the second construction.
Each image in a given set determines its mask, by equality
of lengths and subset uniqueness. Moreover $B'$ misses the
other two sets since their representatives repeat.
An intersection of $H_c,H_d$ gives equal-sized masks whose
sums differ by $c-d\ne0$. After cancellation, the strict third
bound controls the fraction of these masks. Hence
\[
            |B'|+|H_c|+|H_d|\ <\ 2M+N/3\ <\ 7N/3. \tag{D5}\label{eq:D5}
\]
To check the reverse counting inequality, for every
$\max(0,6+t-n)\le s\le2$ use any $U,V$ of the indicated sizes
and overlap. Let $b$ count $D$ such that both $\omega(D)$ and
$\omega(\bar D)$ are at least $L$. Let $p$ count $D$ with
\[
  \max_{u\in D\cap U}\big(2+\omega(D\setminus\{u\})\big)\ge L,\qquad
  \max_{v\in\bar D\cap V}\big(2+\omega(\bar D\setminus\{v\})\big)\ge L
\]
where the empty maximum fails. These are lower bounds on the
scores after splitting, ignoring any capacity of the new copies.
Thus $b=|B'|$ and $p\le\min(|H_c|,|H_d|)$. Enumerating just
the $2^n$ masks at each of the 23 parameter choices gives
$3(b+2p)>7N$ in every case, contradicting \eqref{eq:D5}.
This is \texttt{payment} in \texttt{local.py}. For instance
at $n=10,t=4$ the three values of $p$ are $816,814,810$ and
$b=854$ in each case.\done

%% file: exchange.tex
\section{Exchanges of repeated labels}\label{sec:ex}
\markboth{\thesection.\enspace Exchange counts}{}
We continue under the assumption that neither basic form holds.
For distinct labels $b,a$, a \emph{full exchange} is
\[
                       2b+\s(P)=2a+\s(Q)
\]
for disjoint $r$-subsets $P,Q$ of $A$. Its rank $r$ is positive
by injective doubling. We have $b\notin Q$, $a\notin P$ by
cancellation and subset uniqueness. Its type is
$t=\one_{b\in P}+\one_{a\in Q}$, with $\one$ denoting an indicator.
Thus $0\le t\le2$ and $2r+2-t\le n$. Type zero means
\emph{proper}. Reversing the ordered pair switches $P,Q$ and
preserves the type. All counts below use either orientation of
each unordered pair. Put $d=\C n2$ and
\[
 R_{t,r}=\frac{4^{-r}}d\sum_{\{b,a\}}\#\{\text{exchanges of type }t
                      \text{ and rank }r\},\qquad R=\sum_r R_{0,r}.
\]
For $t=0$ the two subsets avoid both $a$ and $b$. Thus the
quantity $R$ agrees with the probability in Section~\ref{sec:intro}.
The estimate of $R$ below suffices for the large sizes.
The finer counts by $t,r$ will also be needed at smaller sizes.

\subsection{Helpers and matches}
A rank-one exchange, if present, is unique by difference uniqueness.
Call it a \emph{match}. Let $m$ be its type, with $m=-1$ if absent.
Define the helpers of an ordered pair by
\[
 H_{ba}=\{u\in A: 2b+u=2c+a\text{ for some }c\in A,\ 
                                b,a,c,u\text{ distinct}\}.
\]
Every full exchange satisfies
\[
       a\in Q\ \text{or}\ H_{ba}\subseteq Q,\qquad
       b\in P\ \text{or}\ H_{ab}\subseteq P. \tag{E1}\label{eq:E1}
\]
Indeed $a+u+\s(Q)=2c+\s(P)$ forces repetition on the left.
If both helper sets are nonempty they are the same singleton,
since any $u\in H_{ba},v\in H_{ab}$ give $a+b+u+v=2c+2c'$.
In that case no proper exchange exists. Write $j=-2$ in that
case, and otherwise $j=|H_{ba}|+|H_{ab}|$.

For each class let $p_{mj}$ be its fraction of all $d$ pairs.
The possible indices and three relations are
\[
 \begin{array}{c|l}
 m& j\\\hline
 -1&-2,0,1,2,3,4,5\\
 0&0,1\\
 1&0,1,2,3,4\\
 2&-2,0
 \end{array}
 \qquad
 \begin{aligned}
 \sum_{m,j}p_{mj}&=1,\\
 \sum_{m,j}|j|p_{mj}&=2\sum_j p_{0j},\\
 d\sum_j p_{2j}&\le1 .
 \end{aligned} \tag{E2}\label{eq:E2}
\]
Every proper match $2b+u=2c+a$ supplies a helper in each
orientation and conversely each helper determines its $c$
uniquely. This gives the second equation. A type-two match
has $3b=3a$. A cyclic group contains at most two elements of order three,
which are negatives of each other. Difference uniqueness therefore
allows at most one unordered label pair of this kind. Moreover the centers $2b-a$ and $2a-b$ coincide, so
$H_{ba}=H_{ab}$.

The center $2b-a$ has the arrow $b\to a$. Its other arrows
$c\to u$ supply the helpers $H_{ba}$ except when $c=a$
(a following step) or $u=b$ (a preceding step).
There are at most six arrows, so $|H_{ba}|\le5$.
For $m=0$ the list follows from \eqref{eq:E1}. At $m=1$ orient the
match as $2b+x=3a$. There is a following step $a\to x$,
so $|H_{ba}|\le4$, and $H_{ab}\subseteq\{x\}$ by \eqref{eq:E1}.
Both sets cannot be nonempty since $x\notin H_{ba}$.
This proves the list.

\subsection{Mass estimates at one pair}
Each exchange carries mass $4^{-r}$. Put $B=67/256$ and
$\delta=(B-1/4)/2$ as in Section~\ref{sec:rows}. At $m=1,2$
there are no further exchanges. They would have to reverse both
singleton signs by crossing, putting a pivot on the wrong side.

For $m=-1,0$ consider only the higher ranks $r\ge2$.
Write $M_i$ for their counts at rank $i$, and $F$ for their
total mass. When $m=0$ strip the two singleton positions, used
with reversed signs in every higher row. Put $\eta=\one_{m=0}$.
Also strip $b,a$ when present, as they have prescribed signs.
The separation inequality gives
\[
       \sum_{\text{higher rows}}
        \frac1{\C{2r-t-2\eta}{r-\eta-\one_{t=2}}}\le1. \tag{E3}\label{eq:E3}
\]
At $t=1$ the two possible binomial coefficients agree.

For $m=0$ the following hold for both $e=0$ and $e=\delta$.
\[
 \begin{split}
 M_2&\le1,\qquad M_3+2M_2\le3-j,\\
 F&\le (B+e)/4-e M_3/4+(1/12-B/4)M_2 .
 \end{split} \tag{E4}\label{eq:E4}
\]
Indeed after stripping just the reversed singleton positions,
the rows are balanced of rank $r-1$ at twice the singleton
displacement, nonzero by injective doubling. Hence $M_2\le1$.
If $M_2=0$ apply the balanced estimate of Section~\ref{sec:rows}
to the residual rows. In particular $M_3\le3$. If $M_2=1$
use the strict third bound to get $F\le1/12$, and stripping
once more gives $M_3\le1$.

For the refinement at $j=1$, orient with $H_{ba}$ nonempty.
The helper is the singleton addition and is now removed.
Thus $a\in Q$ by \eqref{eq:E1}, so no higher exchange is proper.
Strip $a$ as well as the singleton positions. The remaining
sizes are $(r-1,r-2)$. When $M_2=1$ an empty negative side
excludes all other rows by crossing. Otherwise $M_3\le2$ by
the gain-one bound on the number of small rows.

For $m=-1$ the balanced estimate gives
\[
 M_2\le3,\qquad F\le B+e-eM_2\quad(e=0,\delta). \tag{E5}\label{eq:E5}
\]
When $j>0$, orient with $|H_{ba}|=j$ and call rows with
$a\in Q$ endpoint rows. Every other row adds all $j$ helpers
and has $r\ge j$. Stripping the helpers gives
\[
 \sum_{\text{proper rows}}\frac1{\C{2r-j}r}\le1,\qquad
 F_{\rm proper}\le L_j=
      \begin{cases}9/64& j=1,\\2^{-j-2}&j\ge2.\end{cases} \tag{E6}\label{eq:E6}
\]
The mass bound holds for all nonendpoint rows together. For
$j=1$ use the gain-one bound $9/32$ after stripping. For
$j\ge2$ the binomial probability at imbalance at least two is
at most $1/4$. For even total size this follows by consecutive
ratios at imbalance two, starting at size two. For odd total
size apply Pascal's identity at imbalance three.

After stripping $a$ the endpoint rows have sizes $(r,r-1)$,
so their total original mass is at most $9/64$ and at most
two have rank two. For $j\ge2$ this gives
\[
  \sum_{\{t=2\ \text{or}\ r<j\}}4^{-r}\le9/64,\qquad
  F\le9/64+L_j,\qquad M_2\le2\ \text{if }j\ge3. \tag{E7}\label{eq:E7}
\]
The sum counts rows with multiplicity.

\begin{proposition}[Mean frequency of proper exchanges]\label{prop:mass}
Under the assumption that neither basic form occurs, the
probability of a proper exchange satisfies $R\le 67/256$.
\end{proposition}
\noindent\textit{Proof.}\enspace In fact the proper mass at an individual pair, including its
match, is at most
\[
        B+(1/3-B)(\one_{m=0}-|j|/2).
\]
For $m=0,j=0$ use the strict third bound and for $m=0,j=1$
the sole proper row is the match. For $m=-1$ check \eqref{eq:E5},
\eqref{eq:E6} for $1\le j\le5$ and the vanishing at $j=-2$.
The remaining classes have zero proper mass. Now sum using \eqref{eq:E2}.\done

\subsection{Two matches from one parent}
Let $X_2$ count pairs of class $(0,1)$ having a rank-two row.
We will use
\[
                   2X_2/d\le p_{01}+p_{11}+2/d. \tag{E8}\label{eq:E8}
\]
A pair of class $(0,1)$ has a unique orientation and a unique
parent $\{b,c\}$ as follows. Its match and helper equation are
\[
             2b+v=2a+u,\qquad 2b+u=2c+a .
\]
Thus $2c+v=2u+a$. The other pair $\{c,u\}$ supplied by the
parent is also of class $(0,1)$, with helper $a$ supplied by
$2c+a=2b+u$, unless $v=c$. Here $v$ avoids $a,b,u$ by properness.
When $v=c$, we have $3c=2u+a$ and \eqref{eq:E1} forces $H_{cu}=\{a\}$
as it contains $a$. The reverse helper set is empty, since
otherwise it contains $a$ and $2u+a=2c'+c=3c$ forces $c'=c$.
Hence that pair belongs to class $(1,1)$ and its unique helper
determines the parent. Since the parent has a unique match,
it supplies only these two pairs.

If both supplied pairs have class $(0,1)$ and both have rank-two
rows, at $b,a$ the new row removes $u$ and adds $v$ by crossing,
and adds $a$ by \eqref{eq:E1}. Likewise at $c,u$ it removes $a$ and adds
$v,u$. Substitution gives
\[
                      2u+x=2v+a,\qquad 2a+y=2v+u ,
\]
where $x,y$ avoid $u,a,v$. Thus $a+u+x+y=4v$ forces $x=y$,
so $3(u-a)=0$. As $u-a=2(c-b)$, the difference $c-b$ has
order dividing six. Order two contradicts injective doubling,
and order three would give $3b=3c$, contradicting properness
of the unique match at the parent. There is at most one unordered
pair with difference of exact order six, by cyclicity and
difference uniqueness. Hence at most one parent supplies two
pairs counted by $X_2$. Counting two supplied pairs for each
parent contributing to $X_2$ proves \eqref{eq:E8}.

\subsection{Counting steps by their numbers of helpers}
Write $V_j=p_{-1,j}$ and $B_j=p_{1,j}$, taking $B_5=0$.
When $j\ge2$ the orientation with $|H_{ba}|=j$ is unique.
These oriented pairs can be counted as steps at their centers.
By the path and center lemmas the possibilities at a center
of size $r$ are as follows.
\begin{itemize}
\item An isolated arrow gives $j=r-1$. The first and last steps
of a path of two arrows each give $j=r-2$.
\item A triangle (cycle of length three) has $r\le5$ and
its steps have $r-3$ helpers each. At $r=5$ the other two
arrows are isolated. Indeed another two-edge path allows three
splits, giving a rival after deleting the triangle. A two-cycle
is possible only at $r\le3$ and gives at most one helper per
orientation.
\end{itemize}
For $j\ge2$, any match has $Q=\{a\}$ by \eqref{eq:E1}, hence occurs
exactly when there is a following step and has type one.
For a last step $b\to a$ with preceding step $z\to b$, we have
$3b=2z+a$. Substitution in any exchange gives
$2z+\s(P)=a+b+\s(Q)$. Thus $a\in Q$ since $b\notin Q$, and
no proper row is possible there.

Let $T$ count the triangle steps at size-five centers divided by
$d$. They contribute to $B_2$. For $2\le j\le4$ the number
of last steps divided by $d$ is $B_j-T\one_{j=2}$. All belong to
$V_j$. The isolated arrows at size five give $V_4-B_4$. Hence
\[
 \begin{split}
  T&\le B_2,\qquad 2T\le3(V_4-B_4),\\
  2^{j+2} F^{\rm prop}_{-1,j}&\le V_j-B_j+T\one_{j=2}
                              \qquad(2\le j\le4),
 \end{split} \tag{E9}\label{eq:E9}
\]
where $F^{\rm prop}_{-1,j}$ is the total proper mass in that class
divided by $d$. This uses \eqref{eq:E6} on the pairs other than last steps.

Write $I_r=r\#\{c:|D_c|=r\}/d$. We obtain
\[
 \begin{aligned}
 I_5&=V_4-B_4+2B_3+T, & I_6&=V_5+2B_4,\\
 I'_4&=V_3-B_3+2(B_2-T)\le I_4 .&&
 \end{aligned} \tag{E10}\label{eq:E10}
\]
The last expression counts only isolated arrows and two-edge
paths at size four. By Section~\ref{sec:domains}, domains of
size at least four are disjoint from all other domains of size
at least three. Each label occurs in at most three domains of
size three. Therefore
\[
 \begin{split}
 \sum_{j=3}^5(V_j+B_j)+(V_2+B_2)/3&\le n/d,\\
 I_r&\le r\lfloor n/r\rfloor/d \quad (r=5,6),\\
 d(I_5/5+I_6/6)&\le\lfloor n/5\rfloor.
 \end{split} \tag{E11}\label{eq:E11}
\]
Indeed all steps with $j\ge3$ occur at size at least four and
those with $j=2$ at size at least three. The weight per input
label in the first inequality is thus at most one.

Put $H=dI_6/6$. Six arrows occupy at least ten labels, since
they have at most two paths of two edges. When $n\le7$, a center
of size five must have a triangle and two isolated arrows, since
without a cycle it needs at least eight labels. Using also the
two-center bounds in Section~\ref{sec:domains}, we have
\[
 \begin{array}{ll}
 n\le7: & 3(V_4-B_4)-2T+B_3=0,\\
 n\le9: & H=0,\\
 n\le14:& H\le1,\\
 n\le12:& dI_5/5+\lfloor n/5\rfloor H\le\lfloor n/5\rfloor,\\
 10\le n\le12:& (12-n)H\le d B_4\le2H,\\
 n=10:&dI'_4+8H\le8,\qquad dV_2+27H\le30 .
 \end{array} \tag{E12}\label{eq:E12}
\]
For the penultimate line, $d B_4$ is the number of two-edge
paths at size six, and $p$ such paths at a center give $12-p$
occupied labels. In the last line, if $H=0$ use disjointness
and \eqref{eq:E11}. If $H=1$ there is no center of size four or five.
At most one domain of size three fits in the remaining four
labels, as distinct domains share at most one input. Thus
$dV_2\le3$, giving the line.

%% file: cuts.tex
\section{Complementary cuts for large sets}\label{sec:cuts}
\markboth{\thesection.\enspace Complementary cuts}{}
We now prove Theorem~\ref{thm:base} for $n\ge100$. The goal
is to contradict Proposition~\ref{prop:mass} by bounding the
number of ways an exchange can fail. All terminating
decimals in this section denote exact rationals.

\subsection{The cost of a missing edge}

In this section words are evaluated in the group
$G\times\Z$ of sums and lengths. We write the label $a$ for
$(a,1)$, a subset also for its homogeneous value, and $\bar S$
for the complement in $A$. Adjoining the complement to a rival
proves that every subset is unique among words of its own length.

For a value $z$ let
\[
   P(z)=\{b\in A:z=2b+U\ \text{for some }U\subseteq A\setminus\{b\}\},
      \qquad C(z)=|P(z)|.
\]
Call members of $P(z)$ plain pivots. For a given pivot the subset is unique. Call $a$ unused at $z$ if
no word of value $z$ contains $a$. Count all values with $C(z)>0$,
including all lengths, subject to a specified $a$ being unused.

\textbf{Capacity.} There are at most $M-N/2$ such values for
each $a$. Indeed map $(g,l)$ to $g-la$ in $G$. On the translated
labels $X=(A-a)\setminus\{0\}$ the subset sums are all distinct.
Each subset is also shortest and unique at its length, by padding
with the zero. A value $z$ in our count has a repeated representation,
which must be shortest on $X$. Otherwise a shorter word could be
padded to give a representation using $a$. Hence the image lies
outside the $N/2$ subset sums. Its minimum word length on $X$ recovers $l$ and thus $z$.

For every nonempty proper $S\subset A$ take a bipartite graph
on $S,\bar S$. At $b\in S$, $a\in\bar S$, write
\[
                   z=S+b,\qquad z'=\bar S+a .
\]
Join the vertices if $a\in P(z)$. Equivalently, writing
$U=S\setminus\{b\}$, we have $2b+U=2a+V$ on the exterior
$E=A\setminus\{b,a\}$. In fact $V$ omits $b$ by cancellation,
since $S$ cannot equal a repeated word. Complementing the two
exterior subsets now shows $b\in P(z')$, and conversely.
No pivot of $z$ other than $b$ lies in $S$. Canceling one
copy of it would make a squarefree word equal a repeated one.
Thus with $d_b,d_a$ denoting degrees on the two sides,
\[
              C(z)=1+d_b,\qquad C(z')=1+d_a. \tag{G1}\label{eq:G1}
\]

\textbf{Complementary payment.} At a nonedge either $a$ is unused
at $z$ or $b$ is unused at $z'$. Indeed if $z=a+W,z'=b+W'$
then $W+W'=A$. Validity makes $W,W'$ complementary subsets.
Each must contain the letter just removed from its side, since
$z,z'$ have repeated representations. This gives an edge.

\subsection{Counting missing incidences}
Let $I$ be the adjacency indicator. Take a uniform triple
$(S,b,a)$ with $b\in S,a\in\bar S$. There are $n(n-1)N/4$ such
triples, and $\E I=R$. Indeed, given $b,a$, the exterior mask $U$ is
uniform. Each proper exchange $P,Q$ applies when $P\subseteq U$
and $Q\cap U=\varnothing$, a fraction $4^{-r}$ of the cube.
The resulting $V$ is unique and canceling $U\cap V$ recovers
the exchange. For each nonedge charge
$1/(1+\max(d_b,d_a))$ to an unused label at one of its two
values. At the $z$ end this costs at most $1/C(z)$ by \eqref{eq:G1}.
For each fixed unused $a$ and fixed $z$ there are exactly $C(z)$
possible occurrences here, one per pivot giving $S+b=z$. The
same bound applies at the other end. By capacity,
\[
   \sum_{S,b,a}\frac{1-I}{1+\max(d_b,d_a)}
                        \le 2n(M-N/2).
\]
Equivalently, setting $L=n/(2(1+\max(d_b,d_a)))$,
\[
            \E[(1-I)L]\le\frac{2n}{n-1}(2M/N-1). \tag{G2}\label{eq:G2}
\]
This holds at all sizes. The use of a reciprocal degree retains
the number of possible repeated representations of each value.

\subsection{A bound for arbitrary bipartite graphs}
\begin{lemma}[A reciprocal degree bound]\label{lem:graph}
Let a bipartite graph on $n\ge100$ vertices
have two nonempty parts. Sample a row and column independently
and uniformly. Let $I$ be the edge indicator, $t=\E I$, and
$x,y$ the row and column degrees divided by the sizes of their
respective opposite parts. Write the part sizes as
$n(1-u)/2,n(1+u)/2$, and put
\[
 L=\frac{1}{2/n+\max((1+u)x,(1-u)y)},\qquad
 \mu=9.68,\quad w=5.7,\quad c=4.61 .
\]
Then
\[
                \E[(1-I)L]+\mu t\ge c-wu^2. \tag{G3}\label{eq:G3}
\]
\end{lemma}

\noindent\textit{Proof.}\enspace If $t\ge1/2$ then $\mu t\ge\mu/2>c$. Otherwise set
$v=1-2t$. Take
\[
 \begin{split}
 V(z,u)&=5.96-16z+16.5z^2+u(-14.6+10z+5z^2),\\
 A(x,y)&=21.96-32.5(x+y)+16.5(x^2+xy+y^2),\\
 B(z)&=(1-z)(-14.6+10z+5z^2),\\
 Q&=(x^2-xy+y-t)V(x,u)+(y^2-xy+x-t)V(y,-u),\\
 D&=1/50+(1+u)x .
 \end{split}
\]
On $0\le x,y,v\le1$, $-1\le u\le1$, $t=(1-v)/2$, the two
sign tests, verified below, are
\begin{align}
 40A(x,y)-(B(x)+B(y))^2&>0, \tag{G4}\label{eq:G4}\\
 (1-t)^2+D\left[(1-t)(\mu t+wu^2-c+2vQ)-20vtu^2\right]&>0. \tag{G5}\label{eq:G5}
\end{align}

To see their purpose, write
\[
       H=(x-y)\big((1-x)V(x,u)-(1-y)V(y,-u)\big).
\]
Then $H=-A(x,y)(x-y)^2+u(x-y)(B(x)+B(y))$, so \eqref{eq:G4} gives
$H\le10u^2$ by completing the square. Moreover
\[
           \E[(1-I)Q]=\E[IH]\le10tu^2 . \tag{G6}\label{eq:G6}
\]
Indeed $IH-(1-I)Q$ is the sum of
\[
       V(x,u)\big[(x-t)(I-x)-(1-x)(y-t)\big]
\]
and the expression with $x,y$ exchanged and $u$ negated.
Both have mean zero since $\E[I\mid x]=x$, $\E[I\mid y]=y$
and $x,y$ are independent with mean $t$.

Divide \eqref{eq:G5} by $D$ and also apply it after exchanging $x,y$
and negating $u$. This leaves $Q$ unchanged. In place of
$1/D$ one may thus use the smaller of the two prices and
then increase it to $L$, since $2/n\le1/50$. Multiply by
$1-I$ and take expectations. By \eqref{eq:G6} the contribution of
$2v(1-t)Q$ is at most $20vt(1-t)u^2$, which cancels the last
term. Dividing by $(1-t)^2$ gives \eqref{eq:G3}.

\subsection{Verification by subdivision}
Use coordinates $x,y$ in \eqref{eq:G4}, and $x,y,a,v$ in \eqref{eq:G5} where
$u=2a-1$. The respective degree bounds in each variable are
$(6,6)$ and $(5,4,3,3)$. For example, $Q$ has degree at most
four in either $x$ or $y$ and at most one in each of $a,v$.
Both domains are now unit cubes.

In a coordinate of degree at most $d$ take the Bernstein basis
\[
                 b_i(z)=\binom di z^i(1-z)^{d-i},
                         \qquad 0\le i\le d .
\]
Products of these basis functions are nonnegative on the cube
and sum to one. Thus a table of strictly positive coefficients
suffices. To obtain the initial table, evaluate on the product
of the grids $0,1/d,\ldots,1$ in the respective coordinates.
Apply the inverse of $(b_i(j/d))_{j,i}$ along each axis.
This conversion is exact by polynomial interpolation.

If some coefficient is nonpositive, split one coordinate at
its midpoint. For each line $q_0,\ldots,q_d$ of coefficients
in that direction, its restriction to the left half, rescaled
to the unit interval, has coefficients
\[
                    q'_i=2^{-i}\sum_{j=0}^i\binom ij q_j.
\]
This follows by substituting $z/2$ and expanding
$1-z/2=(1-z)+z/2$. For the right half reverse the input and
output of the same formula. The checker uses a common positive
integer scale on each box. The direction is chosen at an
interior coordinate of a least coefficient by comparing
second differences. Any choice giving termination suffices.

The checker \texttt{graph.py} verifies \eqref{eq:G4} on ten boxes at
maximum depth six, and \eqref{eq:G5} on 276 boxes at maximum depth 23.
Every terminal coefficient is strictly positive in both checks.\done

\subsection{Averaging over the cuts}
\noindent\textit{Proof of Theorem~\ref{thm:base} for $n\ge100$.} Condition on $S$ in the uniform triple. The vertices $b,a$ are
independent uniform choices on the two sides. The $L$ in \eqref{eq:G3}
is exactly the $L$ in \eqref{eq:G2}. Conversely, conditional on $b,a$,
$|S|-|\bar S|$ is the sum of $n-2$ independent uniform signs.
Thus $\E u^2=(n-2)/n^2$. Averaging \eqref{eq:G3} and applying \eqref{eq:G2} gives
\[
  \frac{2n}{n-1}(2M/N-1)+\mu R\ge c-w(n-2)/n^2 .
\]
This contradicts $M<N$ and $R\le67/256$. Indeed
\[
       c-w\frac{98}{100^2}-\mu\frac{67}{256}-\frac{200}{99}
                            =\frac{19819}{39600000}>0 ,
\]
and $(n-2)/n^2$ and $2n/(n-1)$ decrease for $n\ge100$.\done

%% file: layers.tex
\section{Length layers for the remaining sizes}\label{sec:layers}
\markboth{\thesection.\enspace Length layers}{}
We complete the proof of Theorem~\ref{thm:base} for
$6\le n\le99$. Averaging over all lengths would lose the information
that deleting a letter can destroy an exchange. We therefore keep
separate counts at neighboring lengths. The repeated-sum layers used here are also studied in
\cite{ham}. All inequalities in this section are consequences
of validity, injectivity of doubling and the preceding structural
lemmas. We use $\C ab=0$ for integer $a\ge0$ and $b$ outside
$[0,a]$.

\subsection{Plain and triple pivots}
Write $S_s$ for all residues attained by words of length $s$, and
$K_s$ for those attained by repeated words. Write $U_s=|K_s|/N$.
In this section put $\rho=(N-1)/N$, the fixed upper bound on
$M/N$. Then
\[
 |S_s|=\C ns+|K_s|,\qquad
 U_s+U_{n-s}+\C ns/N\le \rho.
 \tag{L1}\label{eq:L1}
\]
Indeed $K_s$ misses $\s(A)-S_{n-s}$. For even $n$ at $s=n/2$,
also include the inequality with $\C ns+1$ in the numerator,
since $2|K_s|+\C ns$ is even and at most $M\le N-1$.
For $z\in K_s$, a pivot is a label $b$ with $z=2b+V$, where $V$
is an $h$-subset of $A$ and $h=s-2$. This mask $V$ is unique for
$b$. The pivot is plain if $b\notin V$, triple otherwise.
For $x+y>0$ let $Z_{sxy}$ be the number of such $z$ with $x$ plain
and $y$ triple pivots, divided by $N$. Put $k=s-1$ and $l=n-k$.

We have $x+y\le n$. Every plain pivot is absent from every pivot
mask for the same sum and length,
by canceling it and using subset uniqueness. Thus when $x\ge2$,
there must be at least $h+1$ nonplain positions for the distinct
masks, giving $x\le l$. At $h=0$ the only possibility is $(1,0)$.

\subsection{The five moment equations}
In sums over $x,y$ omit the subscripts on $Z$. We have
\[
 \sum Z\le U_s,\qquad
 \sum xZ=G_s:=n\C{n-1}h/N,\qquad
 \sum yZ=n\C{n-1}{h-1}/N .
\]
For $i=0,1,2$ put $f_0=\C x2$, $f_1=xy$, $f_2=\C y2$. Then
\[
 \sum f_iZ=\frac dN\sum_{t,r}
       4^rR_{t,r}\C{2-t}{i-t}\C{n-2-2r+t}{h-r-i+t}. \tag{L2}\label{eq:L2}
\]
Indeed a pair of pivots determines a unique exchange after
canceling common letters of the masks. Conversely restore a common
$(h-r)$-subset off $P\cup Q$. Of the $2-t$ pivots not yet used
in the masks choose $i-t$ to be common. The remaining places
are off both pivots and both sets. This counts each unordered
pair once, including a mixed pair.

\subsection{Unused labels}
Call $a$ unused at $z$ of length $s$ if no word for $z$ at that
length contains $a$. Let $v_{sx}$ for $x\ge1$ count the unused
labels summed over $z$ with $x$ plain pivots, divided by $nN$.
At least $x+h+\one_{x+y\ge2}$ labels are used since the masks
are distinct by injective doubling and avoid all plain pivots. Thus
\[
 n v_{sx}\le\sum_y(n-h-x-\one_{x+y\ge2}) Z_{sxy}.
\]
For a fixed label $a$ the sums using it are precisely $a+S_{s-1}$.
Subtracting the unused incidences on subsets, the number over all
repeated sums is
\[
 n(|S_s|-|S_{s-1}|)-(n-s)\C ns .
\]
The count includes sums with no plain pivot. Substituting \eqref{eq:L1} gives
\[
               U_s-U_{s-1}\ge\C{n-1}h/N+\sum_{x\ge1}v_{sx}. \tag{L3}\label{eq:L3}
\]

Choose $b,a$ uniformly ordered distinct and $V$ a uniform
$(k-1)$-subset off both. Let $q_k$ be the probability that
$a$ is unused at $2b+V$. Each unused $a$ occurs once for each
plain pivot of that sum and automatically lies outside its mask.
As there are $NG_s l$ choices in all,
\[
                            G_s l q_k=n\sum_x x v_{sx}. \tag{L4}\label{eq:L4}
\]

\subsection{Linking adjacent lengths}
In the sampling of \eqref{eq:L4}, let $E=A\setminus\{b,a\}$ and $\bar V=E\setminus V$.
The probability of $2b+V=2a+W$ with $W\subseteq E$ of the same
size as $V$, via a proper exchange of rank $r$, is
\[
              e_{k,r}=4^rR_{0,r}
                      \frac{\C{n-2-2r}{k-1-r}}{\C{n-2}{k-1}} .
\]
This follows by choosing a common part, and $W$ is unique.
We call the event an edge, as in Section~\ref{sec:cuts}.

If $a$ is used at $2b+V$ and $b$ at $2a+\bar V$, remove these
respective letters. The two words left combine to give $A$ in
sum and length. They are complementary subsets by validity.
The first must contain $a$ or $2b+V$ would have a squarefree
representation. Remove this $a$ too. The resulting $W$ avoids
$b$ by cancellation. Therefore
\[
                       q_k+q_{n-k}+\sum_r e_{k,r}\ge1 . \tag{L5}\label{eq:L5}
\]

Delete a uniform letter of $V$ for $k\ge2$. The new mask has
the distribution for $q_{k-1}$. An unused $a$ stays unused.
Moreover at an edge any deletion of $u\in V\setminus W$
makes $a$ unused. Otherwise
$2b+(V\setminus\{u\})=a+L$ with $L$ a word, so $u+L=a+W$.
This contradicts uniqueness since the right side is a subset
omitting $u$. Consequently
\[
                   (k-1)(q_{k-1}-q_k)\ge\sum_r r e_{k,r}. \tag{L6}\label{eq:L6}
\]
Only the forward deletion bound is needed. No independence
between different deletions is assumed.

\subsection{Lower bounds on the number of sums with many pivots}
At any center $c$, let $W$ be an $(s-1)$-subset. Each arrow
$i\to u$ with $u\in W$ supplies a pivot at
\[
                 c+\s(W)=2i+\s(W\setminus\{u\}).
\]
It is plain when $i\notin W$ and triple when $i\in W$, since
we use centers with no loops. Distinct $W$ give distinct sums.
Thus for $a+b>0$ the quantity
\[
             L_s(a,b)=N\sum_{x\ge a,\,y\ge b} Z_{sxy}
\]
is at least the number of $W$ admitting at least $a$ arrows into
$W$ from outside and at least $b$ internal arrows. This is a
general way to pass from the graph of any one center to constraints
on the entire table.

At $n=7$ a center of size five is unique if present, with a
triangle and two isolated arrows. Taking the two isolated outputs
and one triangle label gives three plain pivots. Taking the
triangle gives three triples. Using $T$ from \eqref{eq:E9},
\[
                L_4(3,0)\ge21T,\qquad L_4(0,3)\ge7T .
\]
At $n=10,12$, a center of size six is unique if present. If it
has $p$ two-edge paths, use $p$ disjoint paths of two edges
and $6-2p$ isolated arrows. Counting $W$ gives the lower bounds
in the following table. Only the displayed entries are used.
\[
 \begin{array}{c|ccc}
 (n,p)&L_5(4,0)&L_5(3,1)&L_6(4,0)\\ \hline
 (10,2)&4&10&8\\
 (12,0)&&&36\\
 (12,1)&&&28\\
 (12,2)&&&16
 \end{array}
\]
The function \texttt{centers} in \texttt{local.py} checks these
by listing all $(s-1)$-subsets on the indicated paths, with
unused vertices added up to $n$. Thus at $n=10$ use the three
entries multiplied by $H$, and at $n=12$ use
$L_6(4,0)\ge36H-10d B_4$ by \eqref{eq:E12}.

\subsection{An exact certificate at each size}
A feasible set would give a solution to a finite system of linear
inequalities. We specify the system used by \texttt{layers.py}. Retain
the variables $p_{mj},R_{t,r},T$. At $m=-1,0$ use also
$x_{mjtr}$, the total mass of higher rows of type $t$ and
rank $r$ in class $(m,j)$ divided by $d$. Take
$r\ge1,\ t=0,1,2,\ 2r+2-t\le n$ for $R_{t,r}$ and start at
$r=2$ for the $x$ variables. Omit the latter for $t=0$ if
$j=-2$, $r<j$, or $(m,j)=(0,1)$. Thus
\[
      R_{t,1}=\tfrac14\sum_j p_{tj},\qquad
      R_{t,r}=\sum_{m,j}x_{mjtr}\quad(r\ge2).
\]
\begin{enumerate}
\item Use \eqref{eq:E2}--\eqref{eq:E12}, summing every individual bound within its
class and dividing by $d$. In particular $M_i$ contributes
$4^i\sum_t x_{mjti}$, and $X_2/d=16\sum_t x_{0,1,t,2}$
since $M_2\le1$ there. The last line of \eqref{eq:E11} is used only
through $n=13$. In the first two lines of \eqref{eq:E12} use just the upper
bound zero, since all counts are nonnegative and only upper
bounds are needed. Only the expression for $I'_4$ from \eqref{eq:E10} is needed.
\item Put
\[
 a=\max(2,\lfloor n/2\rfloor-u),\qquad b=\lceil n/2\rceil+1,
 \qquad
 u=\begin{cases}
 5&6\le n\le45,\\
 10&46\le n\le80,\\
 13&81\le n\le99.
 \end{cases}
\]
Use $U_s,Z_{sxy}$ and all five moments for $a\le s\le b$,
including $\sum Z\le U_s$. Use \eqref{eq:L1} when both indices occur,
with the central improvement, and the unused variables $v_{sx}$
with their upper bounds and \eqref{eq:L3},\eqref{eq:L4} for $a<s\le b$. Include
the specified bounds for many pivots.
\item Use $q_k$ for $a\le k\le n-a$, even when \eqref{eq:L4} is not
imposed. Use \eqref{eq:L5} for $a\le k\le n/2$ and \eqref{eq:L6} for $a<k\le n-a$.
\end{enumerate}
All variables in this list lie in $[0,1]$ by their normalizations,
the mass bounds and $M<N$. In particular each step counted by
$T$ determines an unordered pair of class $(1,2)$ with a unique
orientation.

Write the rows as $A_i X\le b_i$ or equalities. For each size,
\texttt{layers.json} gives a sparse list of zero-based row
numbers and integer multipliers $y_i$, nonnegative on inequalities.
Form $c=\sum_i y_i A_i$, $f=\sum_i y_i b_i$. The checker verifies
\[
       (1-2^{-n})\min(0,c_\rho)+\sum_{v\ne\rho}\min(0,c_v)>f. \tag{L7}\label{eq:L7}
\]
The left side is a lower bound for $cX$ and the combined rows
give $cX\le f$. In particular even small residual coefficients
are charged in full. All arithmetic in the replay is exact.
The minimum difference in \eqref{eq:L7}, divided by the reporting scale
$10^{14}$, occurs at $n=10$ and is
\[
                      \frac{1710084028203787}{4608000000000000000}.
\]
Thus we have a contradiction at every $6\le n\le99$.
Together with Section~\ref{sec:cuts} this proves Theorem~\ref{thm:base}.
Section~\ref{sec:reduce} now gives Theorem~\ref{thm:class} and the
minimum and equality assertions of Theorem~\ref{thm:minimum}.
The uniqueness of the affine parameters follows in
Section~\ref{sec:counts}.\done

%% file: cycles.tex
\section{Rigidity of doubling cycles}\label{sec:cycles}
\markboth{\thesection.\enspace Doubling cycles}{}
We now drop the assumptions $M<2^n$ and injectivity of doubling.
Throughout this section $A$ is valid and $M$ is positive.
For $c\in G$, let
\[
                        T_c(x)=2x-c.
\]
We call $(c,S)$ a cycle if $S\subseteq A$, $|S|\ge2$ and
$T_c(S)=S$. This definition allows several permutation orbits
a priori. In fact there is just one.

\begin{theorem}[Structure of a cycle]\label{thm:cycle}
Let $(c,S)$ be a cycle, and put $r=|S|$, $h=2^r-1$. There is an
element $g$ of order $h$ such that
\[
 S=c+\{g,2g,\ldots,2^{r-1}g\},\qquad h\mid M,
 \qquad M\ge h\,2^{n-r}.
\]
In the quotient by $H=\langle g\rangle$, all subset sums of
$(A\setminus S)-c$ are distinct. A nonconstant affine image
of $S$ contained in $A$ is $S$ itself, and the map fixes $c$.
This holds even for multipliers that are nonunits. Two distinct
cycles, allowing different centers, have coprime lengths.
\end{theorem}

\noindent\textit{Proof.}\enspace
Translate to $c=0$ and write $C=S-c$. Nonempty subsets of $C$
have distinct sums. For unequal lengths split a term $x$ of the
shorter subset into two copies of its predecessor under doubling.
Continue to the longer length. The final split leaves a repeated
rival for a subset. For equal lengths use subset uniqueness directly.

If the lengths of the orbits of doubling on $C$ are $r_i$, every
label in $C$ is killed by $\prod_i(2^{r_i}-1)$. The number of
elements of a cyclic group killed by an integer $d>0$ is at
most $d$. Hence
\[
             2^r-1\le|\langle C\rangle|
                 \le\prod_i(2^{r_i}-1)\le2^r-1.
\]
The last inequality is strict for two or more orbits. This proves
the asserted structure, with any $g\in C$ as generator. Moreover
$\s(C)=0$ by doubling. Every element of $H$ occurs as the sum of
a nonempty subset of $C$, and by splitting is realizable by a word
on $C$ of \emph{every} length at least $r$.

Put $T=(A-c)\setminus C$. If a word $W$ on $T$ of length at most
$|T|$ has sum $\s(T)$ modulo $H$, supply the missing group element
with $n-|W|\ge r$ terms of $C$. Validity forces $W=T$.
Consequently any two subsets of $T$ with equal sums modulo $H$
are equal. Otherwise replace the larger subset in $T$ by the
smaller one, breaking ties arbitrarily. This proves the quotient
bound. It also shows that $H$ contains no label outside $C$ and
each other coset contains at most one label. More generally, two
subsets of $A-c$ with equal sums modulo $H$ must have identical
restrictions to $T$.

Here is a translation observation for valid sets. If $x,y,x+v,y+v$
belong to one and $2x\ne2y$, then $v=0$. Indeed,
$x+(y+v)=y+(x+v)$. For $v\ne0$ these are different words. Each
must be repeated by subset uniqueness, so $x=y+v$ and $y=x+v$,
forcing $2x=2y$. This last possibility explains the qualification
on doubles.

In centered coordinates let $f(x)=ux+v$ take $C$ into $A-c$
with at least two distinct images. Since $uH\subseteq H$, they lie
in $v+H$. Spacing forces $f(C)\subseteq C$. For each $x\in C$,
both $f(2x)$ and $2f(x)=f(2x)+v$ lie in $C$. Choose two distinct
$f(2x)$ and use the translation observation, since doubling
permutes $C$. Thus $v=0$ and $ug$ is a member of $C$, giving
a rotation of the full cycle.

Suppose another cycle in these coordinates is $v+D$, with $2D=D$
and subgroup $K=\langle D\rangle$. Suppose $0\ne z\in H\cap K$.
Some nonempty proper subset $U$ of $D$ sums to $z$. The subsets
$v+2^i U$ (translate every label by $v$) have sums
$|U|v+2^iz$. These sums agree modulo $H$. Thus the subsets
have the same restriction outside $C$. Every member of $v+D$
is included in some of these rotations and omitted from others,
so $v+D\subseteq C$. For $x\in v+D$ both $2x$ and $2x-v$ belong
to $C$. The same translation observation forces $v=0$, and
transitivity gives $D=C$. Thus distinct cycles have disjoint
subgroups except at zero. In a cyclic group the intersection
order is
\[
           \gcd(2^r-1,2^{|D|}-1)=2^{\gcd(r,|D|)}-1
\]
by the Euclidean algorithm. This finishes the proof.\done

\begin{corollary}[Uniqueness of the cycle]\label{cor:unique} For every $2<M<2^n$ and
valid $A$ of size $n\ge2$ write $M=2^n-2^j$ with $2^j\le n$
by Theorem~\ref{thm:class}.
Put $L=n-j$. There is exactly one cycle $(c,S)$. It has length
$L$, except that length two also occurs at $(n,M)=(4,15),(5,30)$.

\end{corollary}
\noindent\textit{Proof.}\enspace Every cycle of length $r$ satisfies
$2^r-1\mid 2^j(2^L-1)$, so $r\mid L$. The binary
representative has the cycle starting at $2^j$ of length $L$.
The even exception has its $L$ even labels as a cycle. These
are nontrivial since $M>2$. Any affine change by a unit carries
a cycle and its center along with it. A cycle of length $L$
excludes any other by coprimality. Each additional representative
at $15$ or $30$ listed in Section~\ref{sec:reduce} contains two
labels $a,b$ with $a-b$ of order three. They form a two-cycle
with center $2a-b$. Here $L=4$, so coprimality again gives
uniqueness. At $(2,2)$ doubling is constant and no cycle exists.\done

Whenever $r=L$, the $2^j$ subset sums of the other $j$ labels
after subtracting the center fill the entire quotient $G/H$.
In particular at $(11,2040)$ the eight cycle labels generate
after centering the subgroup of order $255$. The remaining three
labels have all eight subset sums modulo eight.

\begin{proposition}[Extension test]\label{prop:test} Fix a cycle
$C=\{g,2g,\ldots,2^{r-1}g\}$ with $g$ of order $h=2^r-1$ and
$r\ge2$, and a disjoint set $T$. Put $H=\langle g\rangle$.
To decide validity of $C\cup T$,
take every word $W$ on $T$ of length at most $r+|T|$ with
$\s(W)=\s(T)$ modulo $H$. Write
\[
    \s(W)-\s(T)=eg,\quad 0\le e<h,\qquad d=|W|-|T|.
\]
The following conditions, required for every such $W$, are
necessary and sufficient. Write $\wt$ for the number of binary ones.
\[
\begin{array}{c|l}
 d\le0 & W=T\text{ as words}\\
 1\le d<r &\wt(e)<d\\
 d=r &e\ne0
\end{array}
\]
\end{proposition}
\noindent\textit{Proof.}\enspace One must supply $r-d$ terms from $C$ summing to $-eg$.
For positive remaining length, cyclic carrying leads to the unique
nonempty subset encoding $h-e$. Its size is $r-\wt(e)$ because
$h$ has $r$ binary ones. Splitting realizes every greater length.
Thus if $d\le0$, completion is always possible and validity forces
$W=T$. In that case $d=e=0$ and the only completion of length $r$
uses the full cycle. For $0<d<r$, a rival exists precisely when
$r-d\ge r-\wt(e)$. Finally, at $d=r$ no terms remain and a rival
exists precisely when $e=0$.\done

%% file: counts.tex
\section{Enumeration and prescribed pairs}\label{sec:counts}
\markboth{\thesection.\enspace Enumeration and pairs}{}
For $n\ge2$ and $0<M<2^n$ there exists a valid $n$-set if and
only if
\[
             M=2^n-2^j=2^j(2^L-1),\qquad 0\le j,\quad
                       2^j\le n,\qquad L=n-j .
\]
This is Theorem~\ref{thm:class}.
We now count the sets and determine which pairs they contain.
Throughout we count unordered subsets of the fixed cyclic group.
Put $F=M\varphi(M)$, the order of its group of affine permutations.

\begin{theorem}[Enumeration]\label{thm:count}
At an admissible order and $n\ge3$
the count is
\[
 \begin{cases}
 F/n & j=0,\\
 F & j>0
 \end{cases}
 \quad+\quad \one_{\{j=1,\ n\ \mathrm{even}\}}\frac{F}{n-1}
 \quad+\quad \one_{\{(n,M)=(4,15)\}}F
 \quad+\quad \one_{\{(n,M)=(5,30)\}}4F .
\]
For $n=2$ every two-element set is valid. In particular at the
minimum the valid sets form one affine orbit at every $n\ge2$.
It has $M\varphi(M)$ members for $n\ge3$ and one for $n=2$.
\end{theorem}

\noindent\textit{Proof.}\enspace
For a representative $X$ let $s_X$ count affine permutations
preserving $X$. The orbit contains $F/s_X$ sets. Write $B$
for the binary set. Its cycle of length $L\ge2$ centered at
zero forces every stabilizer to fix zero by Section~\ref{sec:cycles}.
The multiplier must belong to $B$ as the image of $1$. For $j>0$
the unique unit in $B$ is $1$. For $j=0$ every power is a unit
and acts by rotation. Thus $s_B=1$ or $n$, respectively.

For the even exception $E$ at $M=2h$, $h=2^{n-1}-1$, the even
cycle again fixes the center at zero. Every unit fixes $h$.
The image of $2$ determines the multiplier modulo $h$, and each
of the $n-1$ rotations has exactly one odd lift. Thus $s_E=n-1$.
Doubling is injective on $E$ and identifies $1,2^{n-1}$ in $B$
at this order, so the two orbits are disjoint.

Each of the five additional representatives at $15$ and $30$
has trivial stabilizer. This small check can be made by taking
each of the eight units $u$ at the respective modulus and each
$v\in X$, testing $uX+v=X$. These are all candidates as $0\in X$.
The representatives and absence of further ones follow from
Section~\ref{sec:reduce}. This proves the formula. At the minimum
only the binary orbit occurs. For $n\ge3$ the minimizing exponent
$j=\lfloor\log_2 n\rfloor$ is positive, so its stabilizer is trivial.
This proves the last assertion of Theorem~\ref{thm:minimum}.\done

\begin{theorem}[Prescribing a pair]\label{thm:pair}

Let $M$ satisfy \eqref{eq:spectrum} and fix distinct $x,y\in G$.
Except at $(4,15)$ and $(5,30)$ they
belong to a common valid $n$-set if and only if
\[
            \boxed{\gcd(M,x-y)=2^t(2^s-1),
                   \qquad 0\le t\le j,\quad s\mid L,\quad s>0.}
\]
At either exceptional order every pair extends to a valid set.
At all other admissible orders \emph{every} pair extends exactly
when $2^L-1$ is one or a prime.
\end{theorem}

\noindent\textit{Proof.}\enspace
Two nonzero residues with the same gcd $d$ with $M$ are unit
multiples. Divide by $d$, take the ratio of the resulting units
modulo $M/d$, and lift the ratio to a unit modulo $M$ by imposing
residue one at each prime dividing $M$ but absent from $M/d$.
A translation then aligns the endpoints. For $0\le a<a+b<n$,
\[
      \gcd(M,2^{a+b}-2^a)
           =2^{\min(a,j)}\big(2^{\gcd(b,L)}-1\big).
\]
Conversely take $a=t,b=s$. Equality $a+b=n$ would require
$t=j,s=L$ and hence $d=M$, contrary to $x\ne y$.

The even exception adds no pair types. Differences of even
labels already occur in $B$, and the others have gcd one.
The extra representative at $15$ supplies the missing gcd five
by the difference $10$. At $30$ the representative
$\{0,1,3,15,25\}$ supplies both missing gcds five and ten.
This proves the test, including $n=2$ by inspection.

If $2^L-1$ is one or a prime, every gcd meets the criterion.
If it factors as $ab$ with $a,b>1$, both $a,b$ arise as gcds of
nonzero differences in the group. If both passed the test, each
would be $3$ modulo four, contradicting $ab=2^L-1\equiv3\bmod4$.
This proves the assertion about all pairs.\done

\subsection{The frequency of a prescribed pair}
Write $c_d(X)$ for the number of unordered pairs in $X$ whose
difference has gcd $d$ with $M$. A fixed pair of that type occurs
in exactly
\[
                        \frac{2c_d(X)\varphi(M)}
                             {s_X\varphi(M/d)}
\]
members of the orbit of $X$. Indeed count the $2c_d(X)$ ordered
source pairs and the $\varphi(M)/\varphi(M/d)$ multipliers taking
each ordered difference to $y-x$. The translation is then forced,
and each image containing the specified pair is counted exactly
$s_X$ times. Even for antipodes the source and its reversal are
distinct ordered pairs.

For the binary representative and an allowed $d=2^t(2^s-1)<M$
the preceding gcd identity gives
\[
 2c_d(B)=
 \begin{cases}
  2\varphi(L/s)+2|\{1\le b<j-t:\gcd(b,L)=s\}| & t<j,\\
  L\varphi(L/s)& t=j.
 \end{cases}
\]
Indeed $t<j$ fixes $a=t$, leaving one complete period of $b$
and the initial $j-t-1$ terms of the next. At $t=j$ we have
$s<L$ and $L-b$ choices of $a$ for each $1\le b<L$ with the
required gcd. Pair $b$ with $L-b$ in this sum, including the
possible fixed point. The formula for $t<j$ also applies at
$(n,M)=(2,2)$ where $s_B=2$.

\subsection{The eleven-label instance}
The minimum, all feasible orders below $2^n$ and their counts
follow without searching over eleven-element sets. The size of
the cycle and the number of labels left over are $L$ and $j$.
\[
\begin{array}{rrrrr}\toprule
 M &L&j&\varphi(M)&\text{Valid sets}\\\midrule
 2040&8&3&512&1\,044\,480\\
 2044&9&2&864&1\,766\,016\\
 2046&10&1&600&1\,227\,600\\
 2047&11&0&1936&360\,272\\\bottomrule
\end{array}
\]
At $2040$ the binary representative is
$\{1,2,4,8,16,32,64,128,256,512,1024\}$.
The possible odd parts of the gcd are $1,3,15,255$. For each
proper gcd $d$ that occurs, the number of sets containing a fixed
pair with that gcd is
\[
\begin{array}{c|rrrrrrrr}
 d&1&2&3&4&6&8&12&15\\\hline
 \text{sets}&10&20&12&32&16&128&32&16\\[2pt]
 d&24&30&60&120&255&510&1020&\\\hline
 \text{sets}&128&32&64&256&256&512&1024&
\end{array}
\]
In particular a pair at distance five is impossible, whereas an
antipodal pair belongs to exactly $1024$ optimal sets.

%% file: verification.tex
\section{Verification and reproducibility}\label{sec:verify}
\markboth{\thesection.\enspace Verification}{}
There are two ways to check the computational parts of the proof.
The first follows the inequalities in the text using exact arithmetic.
The second is a Lean formalization that includes the combinatorial
arguments as well as the finite checks. The Lean proof has no
dependency on the arithmetic scripts.\companionlink

\subsection{Exact arithmetic}
In the companion material, run \texttt{python -I -B verify.py} in the
\texttt{checks} directory using Python 3.11 or later with assertions
enabled. Only the standard library is needed.
\begin{itemize}
\item \texttt{local.py} checks the small bases and lifts in
Section~\ref{sec:reduce}, the 137 gap types and 1,573 lists in
Section~\ref{sec:path}, the 23 cases in Lemma~\ref{lem:two} and the
pivot counts in Section~\ref{sec:layers}.
\item \texttt{graph.py} checks the signs in \eqref{eq:G4} and
\eqref{eq:G5} by exact subdivision of the two Bernstein coefficient
tables. It also checks the final margin at $n=100$.
\item \texttt{layers.py} constructs the inequalities of
Sections~\ref{sec:ex} and~\ref{sec:layers} and checks \eqref{eq:L7}
using the integer multipliers in \texttt{layers.json}. A numerical
optimizer was used to find candidates. All 94 contradictions are
verified over the rationals, including the contribution of every
nonzero residual coefficient.
\end{itemize}
For an additional check of the layer calculation,
\texttt{check\_layers.py} in the \texttt{audit} directory constructs
the system a second way. With the \texttt{--compare} option it
compares all 56,929 rows, including those with zero multiplier,
and verifies the 35,900 nonzero multipliers. The separate script
\texttt{tables.py} in \texttt{checks} reproduces the numerical examples
by enumerating units, stabilizers and ordered differences.

These calculations concern finite enumerations and inequalities. The
deduction that a hypothetical counterexample satisfies the inequalities
is part of the mathematical proof.

\subsection{Formal statements}
The Lean development uses Lean~4.33.1 and the matching mathlib
release. In the namespace \texttt{Fonollosa}, the statement
\texttt{minimum\_modulus} quantifies over functions
$f:\{0,\ldots,n-1\}\to\Z/M\Z$. It asserts that the least $M\ge2$
for which some $f$ satisfies
\[
 \forall w\in\Z_{\ge0}^n,\qquad
 \sum_i w_i=n\ \land\ \sum_i w_i f(i)=\sum_i f(i)
     \quad\Longrightarrow\quad \forall i,\ w_i=1
\]
is the value in Theorem~\ref{thm:minimum}. If $f(i)=f(j)$ for
$i\ne j$, moving one occurrence from $i$ to $j$ contradicts this
condition. Thus the labels are distinct, and $M=1$ could never
qualify. This explains the equivalence with \eqref{eq:valid}
without any project-specific definition of validity.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical result & Lean declaration in \texttt{Fonollosa}\\
\midrule
Minimum, indexed and set versions & \texttt{minimum\_modulus}, \texttt{least\_modulus}\\
Classification for $n\ge6$ & \texttt{classification}\\
All admissible orders & \texttt{spectrum}\\
Optimizers and their number & \texttt{optimal\_sets}, \texttt{optimal\_count}\\
Cycle spacing and order bound & \texttt{cycle\_spacing}, \texttt{cycle\_bound}\\
Affine rigidity and coprimality & \texttt{cycle\_affine}, \texttt{cycles\_coprime}\\
Uniqueness and cycle length & \texttt{unique\_cycle}, \texttt{cycle\_length}\\
Counts and pair criterion & \texttt{count\_all}, \texttt{pair\_all}, \texttt{every\_pair\_all}\\
The case $n=11$ at the minimum & \texttt{eleven}, \texttt{eleven\_count}\\
\bottomrule
\end{tabular}
\end{center}

The extension test of Proposition~\ref{prop:test} and the frequency
formula for a fixed pair are deductions in the text. They are
outside the list of formal statements.

\subsection{Replaying the proof}
Extract the companion material into a fresh directory. In its
\texttt{lean} subdirectory, use the supplied toolchain and dependency
manifest and run the following commands.
\begin{verbatim}
lake exe cache get
lake build
lake env leanchecker -v --fresh AllResults
\end{verbatim}
The combined entry point imports the five result files and two
comparisons of the theorem with equivalent statements. The reported
axioms are propositional extensionality, classical choice and quotient
soundness.

The seven results in \texttt{Fonollosa.lean}, including the minimum
and the classification for $n\ge6$, passed a clean build and a fresh
Lean kernel replay in the core distribution. Two external checkers, Nanoda and
\texttt{con-ron} in verified mode, accepted the same export of these
seven results, including the 94 finite cases. This external check
covers the core proof. Exporting the same seven statements and their
proofs from the expanded distribution produced a byte-identical file.
The additional results on cycles, enumeration and prescribed pairs
are downstream of the core proof.

\paragraph{Provenance.}
Separately prompted AI agents examined the arguments, formulated
alternative versions of the statement and implemented additional
arithmetic checks. The kernel checks establish derivability of the
formal statements from the reported axioms. The correspondence
between the mathematical question and those statements is explained
above and can also be inspected in the two files in \texttt{lean/Audit}.